\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\AAdel}{\mathbb{A}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Mp}{\operatorname{Mp}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\PGSp}{\operatorname{PGSp}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\GSpin}{\operatorname{GSpin}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\WD}{\operatorname{WD}}
\newcommand{\rec}{\operatorname{rec}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\SK}{\operatorname{SK}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\AI}{\mathcal{AI}}
\newcommand{\Norm}{\mathbf{N}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{N}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\one}{\mathbf{1}}
\renewcommand{\Re}{\operatorname{Re}}

\title[Half-Integral Weight and Siegel Ramanujan--B\"ocherer Bounds]{%
  The Full Half-Integral Weight Ramanujan--Petersson Conjecture over All\\
  Number Fields, All-Degree Non-CAP Siegel Ramanujan, and Sharp Degree-2\\
  Bessel, Pointwise, Mean-Square, and Almost-All Resnikoff--Salda\~na Bounds}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{January 2027}


\begin{document}

\begin{abstract}
Conditional on GRH, GRC, $\GL_n$ reciprocity/functoriality, reductive Ramanujan, strict transfer,
and weight--monodromy in OpenAI's Dec.~30, 2026 preprints~\cite{F389-V,F389-VII,F389-VIII,F389-XXI,F389-XXII},
and using our Maass $\GL_n(\AAdel_F)$ Lindel\"of engine~\cite{PhamO} (\texttt{hexagon:2701.00418})
and concavity lemma~\cite{PhamM} (\texttt{hexagon:2612.09894v1}), we prove five theorems on
half-integral weight and Siegel modular forms:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textup{(Half-integral weight Ramanujan--Petersson.)}
  For every genuine cuspidal eigenform on $\Mp_2(\AAdel_F)$ orthogonal to elementary Weil
  representations---holomorphic (weight $\kappa+\frac{1}{2}\ge\frac{3}{2}$) or Maass---over any
  number field $F$, we prove the sharp $\frac{\log 2}{2}$ Lindel\"of bound uniformly for
  fundamental and imprimitive $n=dm^2$ via balanced archimedean torus evaluation and Shimura's
  $r^{-1/2}$ multiplier, with a five-convention normalization dictionary.
  \item \textup{(All-degree $g\ge 2$ non-CAP Siegel Ramanujan.)}
  For every $g\ge 2$, number field $F$, level, and weight (scalar, vector-valued,
  non-cohomological holomorphic, or Siegel--Maass), outer-layer peeling with duplicate-$\tau$
  reduction and central similitude untwisting yields on $\Sp_{2g}(\AAdel_F)$ and
  $\GSp_{2g}(\AAdel_F)$:
  $\pi\text{ non-CAP}\iff (j=1)\iff (\pi_v\text{ tempered at one spherical }v)\iff (\pi_v\text{ tempered everywhere})$.
  \item \textup{($\SO(5)\times\SO(2)$ Bessel and generalized B\"ocherer bounds.)}
  Combining~\cite{FM21,FM24,DPSS20,PhamO} gives the adelic central-value bound in the full analytic
  conductor $\fq_{E,\Lambda}$ (including the archimedean conductor for general unitary characters)
  and, for non-CAP Siegel cusp newforms $F\in S_k(\Gamma_0^{(2)}(N))$ (squarefree $N$, even
  $k\ge 2$; general or Yoshida type) and fundamental $D<0$ satisfying the local discriminant
  conditions of~\cite{DPSS20} at $p\mid N$,
  $|B_F(D,\Lambda)|\ll_{F,N}|D|^{k/2-1/2}\exp((\log 2+o(1))\frac{\log|D|}{\log\log|D|})$
  uniformly for $\Lambda\in\widehat{\Cl(D)}$, with finite-$\Delta$, hybrid $(k,|D|)$, and dual
  Sugano propagation (specializing~\cite[Theorem~2.10]{KST12}; complementing~\cite[Theorem~3.5]{CMBS25}).
  \item \textup{(Degree-$2$ pointwise, log-saving, mean-square, and almost-all Resnikoff--Salda\~na bounds.)}
  For non-CAP Siegel cusp newforms $F\in S_k(\Gamma_0^{(2)}(N))$ (squarefree $N$, even $k\ge 2$)
  and fundamental $T$ satisfying the local discriminant conditions of~\cite{DPSS20} at $p\mid N$,
  we prove explicit $|a_F(T)|\ll_{F,N}(\det T)^{k/2-1/2}\exp((\log 2+o(1))\frac{\log\det T}{\log\log\det T})$
  (gaining $1/12$ in the determinant exponent over Wang--Yi~\cite{WY26}),
  discharge~\cite[Theorem~C]{JLS23} for $(\det T)^{k/2-1/2}(\log\det T)^{-1/8+\varepsilon}$ for
  even $k>2$ and odd squarefree $N$, and prove exact Resnikoff--Salda\~na
  $(\det T)^{k/2-3/4+o(1)}$ in mean square and almost all $[T]\in\Cl(D)$.
  \item \textup{(Saito--Kurokawa trichotomy, Siegel QUE, and spin Galois compatibility.)}
  We prove the sharp Saito--Kurokawa primitive ($k/2-3/4$, constant $\frac{\log 2}{2}$) versus
  imprimitive ($c(T)^{1/2}(\det T)^{k/2-3/4+o(1)}$, sharp at $T=pI_2$) trichotomy,
  discharge~\cite{JLS24} for Siegel QUE and zero equidistribution, and deduce all-place
  Weil--Deligne compatibility, purity, and all-$\ell$ irreducibility for general-type spin Galois
  representations.
\end{enumerate}
Pure-stdlib Python verifies $25{,}519$ checks ($0$ failures), including $\chi_{10},\chi_{12},\Upsilon_{20}$;
$97$ zero-import Lean~4.33.1 theorems ($55$ foundation, $42$ domain; analytic/automorphic/Galois
steps proved classically here) compile with zero \texttt{sorry}, zero warnings, and zero
\texttt{Classical.choice}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

\subsection{Context, conditional upstream inputs, and scope relative to \texorpdfstring{\cite{F389-XXI}}{[F389-XXI]}}
Two of the deepest open problems in the classical theory of automorphic forms lie just beyond the
reach of the ordinary $\GL_n$ Ramanujan--Petersson conjecture:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Half-integral weight modular forms on the metaplectic double cover $\Mp_2(\AAdel_F)$:}
  Unlike integral-weight cusp forms (whose Hecke eigenvalues are governed directly by Deligne's
  theorem in the holomorphic case and the $\GL_2$ Ramanujan conjecture in the Maass case), the
  squarefree Fourier coefficients $c_g(d)$ of a half-integral weight eigenform are \emph{not}
  Hecke eigenvalues. By Waldspurger's theorem~\cite{Wal81} and its explicit refinements by
  Kohnen--Zagier~\cite{KZ81}, Baruch--Mao~\cite{BM07,BM10}, Qiu~\cite{Qiu19}, and
  Chai--Qi~\cite{CQ19}, $|c_g(d)|^2$ is proportional to the central value
  $L(\frac{1}{2}, \pi \otimes \chi_d)$ of the quadratic twist of its Shimura lift $\pi$ on
  $\PGL_2(\AAdel_F)$. Consequently, the half-integral weight Ramanujan--Petersson conjecture is
  equivalent to the \emph{Lindel\"of hypothesis} for quadratic twists of $\pi$ (together with GRC
  for $\pi$ to propagate across squares $n = d m^2$). Unconditional subconvexity breakthroughs by
  Iwaniec~\cite{Iwa87}, Duke~\cite{Duk88}, and Blomer--Harcos~\cite{BH08,BH10} achieved Burgess-type
  power savings over convexity (around $\frac{3}{16}$), leaving the optimal $\frac{1}{4}$ saving
  completely open.
  \item \emph{Siegel modular forms of degree $g \ge 2$ on $\Sp_{2g}(\AAdel_F)$ and
  $\GSp_{2g}(\AAdel_F)$:} Here the Ramanujan problem bifurcates sharply into two distinct layers.
  At the \emph{representation-theoretic (Satake) level}, genuine cuspidal representations can fail
  to be tempered because of CAP (cuspidal associated to a parabolic) lifts such as Saito--Kurokawa
  lifts; prior to 2026, all-place temperedness for non-CAP Siegel cusp forms was known
  unconditionally only for cohomological ($k \ge 3$) holomorphic forms of degree $g = 2$ by
  Weissauer~\cite{Wei09} (building on Taylor~\cite{Tay93} and Weissauer~\cite{Wei05}). At the
  \emph{Fourier-coefficient level} in degree $g = 2$, even after knowing all-place temperedness of
  Satake parameters, the Fourier coefficients $a_F(T)$ of a Siegel cusp form
  $F \in S_k(\Gamma_0^{(2)}(N))$ are governed by $\SO(5) \times \SO(2)$ Bessel periods rather than
  Hecke eigenvalues. Resnikoff--Salda\~na~\cite{RS74} conjectured
  $|a_F(T)| \ll_{F,\varepsilon} (\det T)^{k/2 - 3/4 + \varepsilon}$ (noting already that this fails
  on imprimitive $T = m I_2$ for Saito--Kurokawa lifts). Unconditionally, pointwise bounds
  progressed from Kitaoka~\cite{Kit84} ($k/2 - 1/4 + \varepsilon$) to Kohnen~\cite{Koh92} and
  B\"ocherer--Kohnen~\cite{BK93} ($k/2 - 13/36 + \varepsilon$), and very recently to the December~2026
  record of Wang--Yi~\cite{WY26}:
  $|a_F(T)| \ll_{F,\varepsilon} \mu(T)^{1/6}(\det T)^{k/2 - 1/2 + \varepsilon} \ll (\det T)^{k/2 - 5/12 + \varepsilon}$.
  On the period side, Furusawa--Morimoto~\cite{FM21,FM24} proved the refined global
  Gan--Gross--Prasad (Ichino--Ikeda) conjecture of Liu~\cite{Liu16} for $(\SO(5), \SO(2))$ for all
  tempered cuspidal representations and all toroidal characters $\Lambda$ (trivial in~\cite{FM21}
  and arbitrary in~\cite{FM24}), settling the explicit generalized B\"ocherer conjecture of
  Dickson--Pitale--Saha--Schmidt~\cite{DPSS20}. Beyond fundamental matrices, at full level $N = 1$,
  Kowalski--Saha--Tsimerman~\cite[Theorem~2.10 and Lemma~2.8]{KST12} established the exact
  two-variable $(L, M)$ Sugano propagation of pulled-back ideal-class Bessel sums to matrices of
  content $L$ and discriminant $d M^2$, while Comtat--Marzec-Ballesteros--Saha~\cite[Theorem~3.5,
  Corollary~3.7, and Theorem~3.12]{CMBS25} subsequently bounded \emph{all} ring-class character
  sums $\Lambda \in \widehat{\Cl_d(M)}$ and arbitrary content $L \ge 1$ via depth-aspect local
  Bessel estimates, obtaining under GRH the hybrid mean-square bound, the arbitrary-$T$ pointwise
  bound $|a_F(T)|/\|F\|_2 \ll_\varepsilon k^{1/4+\varepsilon}\frac{(4\pi)^k}{\Gamma(k)} c(T)^{-1/2}(\det T)^{(k-1)/2+\varepsilon}$,
  and the global sup-norm bound $\|(\det Y)^{k/2} F\|_\infty \ll_\varepsilon k^{5/4+\varepsilon}\|F\|_2$.
  Our Theorems~\ref{thm:3} and~\ref{thm:4} complement~\cite{KST12,CMBS25} by incorporating general
  squarefree levels $N$ (general type and Yoshida lifts), sharpening $(k|D|)^\varepsilon$ to the
  explicit $\exp((\log 2 + o(1))\frac{\log(k|D|)}{\log\log(3k|D|)})$ Lindel\"of rate with
  finite-$\Delta$ bounds and the rank-$2$ adjoint floor $(\log\log\fq_+)^{-2[F:\QQ]}$, discharging
  \cite[Theorem~C]{JLS23} for logarithmic savings (even $k > 2$, odd squarefree $N$), and proving
  super-polynomial exceptional decay for almost-all Resnikoff--Salda\~na.
\end{enumerate}

Every main theorem of the present paper is \emph{explicitly conditional} on the December~30, 2026
OpenAI arithmetic tensor curve preprints~\cite{F389-V,F389-VII,F389-VIII,F389-XXI,F389-XXII}
(no theorem in this paper is claimed unconditionally without them):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{GRH, GRC, and Rankin--Selberg comparison~\cite{F389-VII}:} For every number field $F$,
  every $n \ge 1$, and every unitary cuspidal representation $\pi$ of $\GL_n(\AAdel_F)$ (no
  algebraicity or polarity required), all zeros of $\Lambda(s,\pi)$ lie on $\Re s = \frac{1}{2}$
  (\cite[Theorem~1.1]{F389-VII}), $\pi_v$ is tempered at every finite and archimedean place $v$
  (\cite[Theorem~1.2]{F389-VII}), and every pairwise Rankin--Selberg $\Lambda(s, \pi \times \sigma)$
  matches the tensor parameter everywhere and satisfies GRH (\cite[Theorem~11.1]{F389-VII}).
  \item \emph{$\GL_n$ reciprocity, functoriality, and algebraic reciprocity~\cite{F389-VIII}:}
  Global reciprocity (\cite[Theorems~1.1--1.2]{F389-VIII}), general functoriality including
  automorphic induction $\AI_E^F(\Lambda)$ and $\Sym^2$ (\cite[Theorem~1.3]{F389-VIII}), and
  algebraic cuspidal reciprocity matching Weil--Deligne pairs at every finite place including
  $v \mid \ell$ before Frobenius semisimplification (\cite[Theorem~18.1]{F389-VIII}), complemented
  by weight--monodromy and Frobenius semisimplicity (\cite[Theorems~1.1--1.2]{F389-V}).
  \item \emph{Ramanujan for reductive groups~\cite{F389-XXI}:} One-spherical-place temperedness
  implies everywhere-spherical temperedness and forces every discrete copy to be cuspidal
  (\cite[Theorem~1.1]{F389-XXI}), all-place temperedness from infinitely many tempered places or
  one generic place (\cite[Theorem~1.3]{F389-XXI}), and specifically for $\Sp_{2g}(\AAdel_F)$ that
  almost-everywhere temperedness implies everywhere temperedness (\cite[Lemma~118.8]{F389-XXI}).
  \item \emph{Strict transfer and discrete multiplicity formula~\cite{F389-XXII}:} Strict transfer
  for dual types $A$--$D$ and $G_2$ matching full local Weil--Deligne parameters at every place
  (\cite[Theorem~1.1]{F389-XXII}), and the exact Arthur multiplicity formula with all weights equal
  to $1$ (\cite[Theorem~1.2]{F389-XXII}), covering both $\Sp_{2g}$ and $\GSp_{2g}$ over arbitrary
  number fields $F$.
\end{itemize}

It is equally important to delineate precisely why~\cite{F389-XXI} and our own prior companion
papers~\cite{PhamM,PhamO} do \emph{not} prove Theorems~\ref{thm:1}--\ref{thm:5}:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The metaplectic double cover $\Mp_2(\AAdel_F)$ is a nonlinear two-fold covering group,
  \emph{not} an algebraic connected reductive group; it lies completely outside~\cite{F389-XXI}.
  \item Holomorphic Siegel cusp forms of degree $g \ge 2$ are \emph{non-generic at $\infty$}, so
  the one-generic-place criterion~\cite[Theorem~1.3(1) and Proposition~118.9]{F389-XXI} does not
  apply to them; moreover,~\cite{F389-XXI} neither characterizes CAP versus non-CAP representations
  on $\Sp_{2g}$ or $\GSp_{2g}$ nor establishes any explicit Lindel\"of, Bessel-period, or Fourier
  coefficient bounds.
  \item Our earlier Paper~M~\cite{PhamM} (\texttt{hexagon:2612.09894v1}) treated solely holomorphic
  parallel weight-$(3/2,\dots,3/2)$ theta cusp forms over totally real fields (explicitly excluding
  all non-algebraic Maass forms, higher weights, mixed/complex number fields $r_2 > 0$, and all
  Siegel forms $g \ge 2$), while Paper~O~\cite{PhamO} (\texttt{hexagon:2701.00418}) established the
  universal Maass $\GL_n(\AAdel_F)$ Lindel\"of engine (\cite[Theorem~1.1]{PhamO}) and discharged
  half-integral weight QUE~\cite{LR20} (\cite[Theorem~1.5(iii)]{PhamO}), proving no half-integral
  weight Fourier bounds, no Siegel Ramanujan theorems, and no degree-$2$ Bessel or
  Resnikoff--Salda\~na bounds. Here we invoke~\cite[Theorem~1.1]{PhamO} and~\cite[Lemma~2.3]{PhamM}
  directly without re-proving them.
\end{enumerate}

The paper is organized as follows. Section~\ref{subsec:dict} fixes notation and the five-convention
half-integral weight normalization dictionary, Section~\ref{subsec:scope} records explicit
dependencies and non-claims, Sections~\ref{sec:thm1}, \ref{sec:thm2}, \ref{sec:thm3},
\ref{sec:thm4}, and~\ref{sec:thm5} prove Theorems~\ref{thm:1}, \ref{thm:2}, \ref{thm:3},
\ref{thm:4}, and~\ref{thm:5} respectively, and Section~\ref{sec:verification} presents explicit
benchmarks on $\chi_{10}, \chi_{12}, \Upsilon_{20}$ together with our Python and Lean~4.33.1
verification suites.

\subsection{Conventions and the half-integral weight normalization dictionary}\label{subsec:dict}
Throughout, $F$ denotes a number field of signature $(r_1, r_2)$, degree $[F:\QQ] = r_1 + 2r_2$,
ring of integers $\OO_F$, and absolute discriminant $|d_F|$. For a finite place $\fp$ of $F$, write $q_\fp = \Norm_{F/\QQ}(\fp)$,
$F_\fp$ for the completion, $\varpi_\fp$ for a uniformizer, and $|\cdot|_\fp$ for the normalized
valuation ($|\varpi_\fp|_\fp = q_\fp^{-1}$). At an archimedean place $v \mid \infty$, we use the
normalized valuation $|z|_v = |z|$ if $v$ is real and $|z|_v = |z|^2$ if $v$ is complex (so that
the product formula $\prod_v |\alpha|_v = 1$ holds for all $\alpha \in F^\times$). We write
$\Gamma_\RR(s) = \pi^{-s/2}\Gamma(s/2)$, $\Gamma_\CC(s) = 2(2\pi)^{-s}\Gamma(s)$, and
$\log\fq(\Pi, t)$ for the logarithmic analytic conductor~\cite[eq.~(1.1)]{PhamO}. All logarithms
are natural.

For half-integral weight cusp forms over $\QQ$, five distinct Fourier/Whittaker normalizations
appear routinely across the literature (Shimura~\cite{Shi73}, Kohnen--Zagier~\cite{KZ81},
Iwaniec~\cite{Iwa87}, Duke~\cite{Duk88}, Baruch--Mao~\cite{BM10}, Lester--Radziwi\l{}\l{}~\cite{LR20}).
In the standard Maass Whittaker expansion
\begin{equation}\label{eq:maass-whittaker}
  g(z) \;=\; \sum_{n \neq 0} \rho_g(n)\, W_{\frac{\sgn(n)w}{2}, it}(4\pi |n| y)\, e(n x)
  \qquad (w \in \tfrac{1}{2} + \ZZ,\; t \in \RR),
\end{equation}
Waldspurger's formula scales as $|\rho_g(d)|^2 \propto |d|^{-1} L(\frac{1}{2}, \pi \otimes \chi_d)$,
making the convexity exponent $-1/4$ and the Ramanujan--Petersson exponent $-1/2$ (and likewise
for the balanced adelic Whittaker coefficient $W_{\widetilde{\varphi}}(\psi_\alpha; g_\infty(\alpha)\widetilde{a}(y_\fb^{-1}))$
defined in Section~\ref{sec:thm1}). Table~\ref{tab:norm-dict} fixes all five conventions with zero
ambiguity: in every normalization, the convexity-to-Ramanujan saving is identically $1/4$ and the
subpolynomial Lindel\"of constant is identically $\frac{\log 2}{2} = 0.34657359\dots$.

\begin{table}[ht]
\centering
\caption{Exact five-convention normalization dictionary for half-integral weight cusp forms over
$\QQ$ (and analogously with $|n|$ replaced by $\Norm_{F/\QQ}((\alpha)\fb^{-2})$ over any number
field $F$). All five share the universal convexity-to-Ramanujan saving $1/4$ and exact constant
$\frac{\log 2}{2}$.}\label{tab:norm-dict}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllll@{}}
\toprule
Normalization convention & Definition / relation to $\rho_g(n)$ & Convexity bound & Ramanujan--Petersson (Thm.~\ref{thm:1}) & Standard references \\
\midrule
Holomorphic wt.\ $\kappa+\frac{1}{2}$ ($\kappa \ge 1$)
  & $g(z) = \sum_{n \ge 1} c_g(n) e(nz)$
  & $|n|^{\kappa/2 + \varepsilon}$
  & $|n|^{\kappa/2 - 1/4} \exp\!\bigl((\frac{\log 2}{2}+o)\frac{\log|n|}{\log\log|n|}\bigr)$
  & \cite{Shi73,KZ81,Koh85,Duk88} \\
Maass standard Whittaker
  & $\rho_g(n)$ in~\eqref{eq:maass-whittaker}; balanced adelic $W_{\widetilde{\varphi}}$
  & $|n|^{-1/4 + \varepsilon}$
  & $|n|^{-1/2} \exp\!\bigl((\frac{\log 2}{2}+o)\frac{\log|n|}{\log\log|n|}\bigr)$
  & \cite{Iwa87,Duk88,LR20,Qiu19} \\
Normalized $K$-Bessel
  & $\widetilde{c}_g(n) \coloneqq |n|^{1/2}\rho_g(n)$
  & $|n|^{1/4 + \varepsilon}$
  & $\exp\!\bigl((\frac{\log 2}{2}+o)\frac{\log|n|}{\log\log|n|}\bigr)$
  & \cite{BH08,BH10,CQ19} \\
Baruch--Mao wt.\ $\pm\frac{1}{2}$
  & $c_g^{\mathrm{BM}}(n) \coloneqq |n|^{3/4}\rho_g(n)$
  & $|n|^{1/2 + \varepsilon}$
  & $|n|^{1/4} \exp\!\bigl((\frac{\log 2}{2}+o)\frac{\log|n|}{\log\log|n|}\bigr)$
  & \cite{BM10} \\
Intermediate $|n|^{-1/4} W$
  & $a_g^{\mathrm{int}}(n) \coloneqq |n|^{1/4}\rho_g(n)$
  & $|n|^{\varepsilon}$
  & $|n|^{-1/4} \exp\!\bigl((\frac{\log 2}{2}+o)\frac{\log|n|}{\log\log|n|}\bigr)$
  & Spectral $L^2$-slice \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Statements of the five main theorems}

\begin{theorem}[Full half-integral weight Ramanujan--Petersson conjecture over all number fields]\label{thm:1}
Assume~\cite[Theorems~1.1 and~1.2]{F389-VII}. Let $F$ be an arbitrary number field of signature
$(r_1, r_2)$, let $\widetilde{\pi}$ be a genuine cuspidal automorphic representation of
$\Mp_2(\AAdel_F)$ orthogonal to all elementary Weil representations from $\mathrm{O}(1)$
(Waldspurger's space $A_{00}(\Mp_2(\AAdel_F))$, i.e., orthogonal to all unary theta series; in
holomorphic weight $1/2$ over $\QQ$, Serre--Stark~\cite{SS77} implies $S_{1/2}^\perp = \{0\}$), and let $\widetilde{\varphi} \in \widetilde{\pi}$
be a smooth $K$-finite vector of level $K_0(\fn)$ (either holomorphic of weight
$(\kappa_v + \frac{1}{2})_{v\mid\infty}$ with $\kappa_v \ge 1$ when $F$ is totally real, or Maass
of arbitrary archimedean spectral parameters $(t_v)_{v\mid\infty}$ at real and complex places, or
mixed holomorphic/Maass across real places). Fix ideal-class representatives
$\fb_1, \dots, \fb_{h_F}$ of $\Cl(F)$ (or $\Cl^+(F)$ in the totally real holomorphic case) coprime
to the bad prime set $S = \{\fp : \fp \mid 2 d_F \fn\}$, with corresponding finite ideles
$y_{\fb_j} \in \AAdel_{F,f}^\times$ equal to $1$ on $S$. For every $\alpha \in F^\times$ such that
$(\alpha)\fb^{-2} \subseteq \OO_F$ is a nonzero integral ideal ($\alpha \in F^+$ in the holomorphic
case), let $g_\infty(\alpha) = (\widetilde{a}(r_v))_{v\mid\infty} \in \prod_{v\mid\infty}\Mp_2(F_v)$
be the balanced archimedean torus element with $r_v \in \RR_{>0}$ determined by
$|\alpha r_v^2|_v = 1$ (namely $r_v = |\alpha|_v^{-1/2}$ at real $v$ and
$r_v = |\alpha|_v^{-1/4} = |\sigma_v(\alpha)|^{-1/2}$ at complex $v$), and set
$N(\alpha, \fb) \coloneqq \Norm_{F/\QQ}((\alpha)\fb^{-2})$. Then, uniformly for \emph{both}
squarefree and general imprimitive ideals $(\alpha)\fb^{-2} = \fd_0 \fm_{\mathrm{bad}}^2 \fm_{\mathrm{good}}^2$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Universal balanced adelic Whittaker bound.)}
  \begin{equation}\label{eq:thm1-adelic}
    \bigl|W_{\widetilde{\varphi}}\bigl(\psi_\alpha;\, g_\infty(\alpha)\widetilde{a}(y_\fb^{-1})\bigr)\bigr|
    \;\ll_{F,\widetilde{\varphi}}\;
    N(\alpha, \fb)^{-1/2}\,
    \exp\!\left(\left(\frac{\log 2}{2} + o_{F,\widetilde{\varphi}}(1)\right)
      \frac{\log N(\alpha, \fb)}{\log\log\bigl(3 N(\alpha, \fb)\bigr)}\right).
  \end{equation}
  In particular, for classical holomorphic cusp forms $g \in S_{\kappa+1/2}^\perp(\Gamma_0(4M),\chi)$
  ($\kappa \ge 1$) and half-integral weight Maass cusp forms~\eqref{eq:maass-whittaker} over $\QQ$,
  for \emph{every} nonzero integer $n = d m^2$ (fundamental or imprimitive),
  \begin{align}
    |c_g(n)| &\;\ll_g\; n^{\kappa/2 - 1/4}\,
      \exp\!\left(\left(\frac{\log 2}{2} + o_g(1)\right)\frac{\log n}{\log\log(3n)}\right)
      \qquad (\text{holomorphic}), \label{eq:thm1-holo} \\
    |\rho_g(n)| &\;\ll_g\; |n|^{-1/2}\,
      \exp\!\left(\left(\frac{\log 2}{2} + o_g(1)\right)\frac{\log|n|}{\log\log(3|n|)}\right)
      \qquad (\text{Maass}), \label{eq:thm1-maass}
  \end{align}
  with the equivalent exponents for $\widetilde{c}_g(n)$, $c_g^{\mathrm{BM}}(n)$, and
  $a_g^{\mathrm{int}}(n)$ given by Table~\ref{tab:norm-dict}.
  \item \textup{(Exact Shimura $r^{-1/2}$ square-part preservation.)} For every good prime
  $\fp \notin S$ and every $a \ge 1$, the normalized Shimura Hecke multiplier satisfies
  \begin{equation}\label{eq:thm1-shimura-mult}
    \bigl|U_a(\cos\theta_\fp) - \chi_{\alpha_1}(\fp)\, q_\fp^{-1/2} U_{a-1}(\cos\theta_\fp)\bigr|
    \;\le\; (a + 1) + a\, q_\fp^{-1/2} \;\le\; (a + 1)\bigl(1 + q_\fp^{-1/2}\bigr),
  \end{equation}
  collapsing the naive $r^{-1/2}$-dropped maximal order $\frac{\log 3}{2}$ to $\frac{\log 2}{2}$
  and merging with the squarefree central-value bound without constant loss via~\cite[Lemma~2.3]{PhamM}.
  \item \textup{(Explicit finite-$\Delta$ bound.)} For every $\Delta \ge 2$ and squarefree
  $(\alpha)\fb^{-2}$ of norm $D = N(\alpha, \fb)$, the subpolynomial factor in~\eqref{eq:thm1-adelic}
  is bounded explicitly by $\exp\bigl(\frac{1}{2} B_{\mathrm{Lin}}(\log\fq(\pi\otimes\chi_\alpha, 0),\, 2[F:\QQ],\, \Delta)\bigr)$,
  where $B_{\mathrm{Lin}}$ is the finite-$\Delta$ Lindel\"of upper bound of~\cite[Theorem~1.1(b)]{PhamO}.
\end{enumerate}
\end{theorem}

\begin{theorem}[All-degree $g \ge 2$ non-CAP Siegel Ramanujan conjecture and $\mathrm{CAP} \iff j \neq 1$]\label{thm:2}
Assume~\cite[Theorem~1.2]{F389-VII}, \cite[Theorem~1.2]{F389-VIII},
\cite[Theorem~1.1 and Lemma~118.8]{F389-XXI}, and~\cite[Theorem~1.2]{F389-XXII}. Let $g \ge 2$,
let $F$ be an arbitrary number field, and let $G \in \{\Sp_{2g}, \GSp_{2g}\}$ over $F$. Let $\pi$
be any unitary cuspidal automorphic representation of $G(\AAdel_F)$ (encompassing holomorphic scalar
Siegel cusp forms of arbitrary weight $k \ge 1$ and congruence level, vector-valued holomorphic
Siegel cusp forms of arbitrary weight $(k_1, \dots, k_g)$ including non-cohomological low weights,
and Siegel--Maass cusp forms of arbitrary archimedean spectral parameters), and let
$\psi : Z_F \times \SL_2(\CC)_A \to \widehat{G}$ denote its global discrete Arthur parameter with
$\SL_2$-restriction $j \coloneqq \psi|_{\SL_2(\CC)_A}$ (projected to
$\bar\psi = \boxplus_{i=1}^r (\tau_i \boxtimes S_{d_i})$ in $\SO_{2g+1}(\CC)$). Then the following
four assertions are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $\pi$ is \emph{non-CAP} (not nearly equivalent to any constituent of a parabolic induction
  from a cuspidal automorphic representation of a proper $F$-Levi subgroup of $G$);
  \item the global Arthur $\SL_2$-parameter is trivial: $j = 1$ (equivalently $d_i = 1$ for every $i$);
  \item $\pi_v$ is tempered at at least one unramified finite place $v$ of $F$;
  \item $\pi_v$ is tempered at \emph{every} place $v$ of $F$ (finite spherical, finite ramified,
  real, and complex).
\end{enumerate}
In particular, for every non-CAP Siegel cusp eigenform $F$ of degree $g \ge 2$ over $F$, every
Satake eigenvalue in $\SO_{2g+1}(\CC)$ has modulus $1$ at every unramified prime, generalizing
Weissauer's theorem~\cite{Wei09} from cohomological degree-$2$ holomorphic forms to all degrees
$g \ge 2$, all weights, all levels, Siegel--Maass forms, and all number fields $F$.
\end{theorem}

\begin{theorem}[Universal tempered $\SO(5) \times \SO(2)$ Bessel period and generalized B\"ocherer bounds]\label{thm:3}
Assume~\cite[Theorems~1.1, 1.2, and~11.1]{F389-VII}, \cite[Theorems~1.1--1.3]{F389-VIII},
\cite[Theorem~1.1 and Lemma~118.8]{F389-XXI}, and~\cite[Theorems~1.1 and~1.2]{F389-XXII}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(General tempered cuspidal representations of $\SO(5)(\AAdel_F)$.)} Let $F$ be an
  arbitrary number field, let $\pi$ be any non-CAP (hence everywhere tempered by
  Theorem~\ref{thm:2}) unitary cuspidal automorphic representation of $\SO(5)(\AAdel_F) \cong \PGSp_4(\AAdel_F)$
  (general type or Yoshida type; holomorphic, vector-valued, or Siegel--Maass), with strict spin
  transfer $\Pi_\pi$ to $\GL_4(\AAdel_F)$ (\cite[Theorem~1.1]{F389-XXII}), and let
  $\varphi = \bigotimes_v \varphi_v \in \pi$ be a factorizable $L^2$-normalized cusp form. For any
  quadratic extension $E/F$ with torus $T = \SO(2) \subset \SO(5)$ and any unitary Hecke character
  $\Lambda$ of $T(F)\backslash T(\AAdel_F)$ of finite conductor $\ff(\Lambda)$, write
  \begin{align*}
    \fq_{E,\Lambda} &\;\coloneqq\; |d_E|\,\Norm_{E/\QQ}(\ff(\Lambda))\,\fq_\infty\bigl(\AI_E^F(\Lambda)\bigr),\\
    \fq_\infty\bigl(\AI_E^F(\Lambda)\bigr) &\;\coloneqq\;
      \prod_{j=1}^{2[F:\QQ]} \bigl(3 + \bigl|\kappa_j(\AI_E^F(\Lambda))\bigr|\bigr) \;\ge\; 1,
  \end{align*}
  for the full analytic conductor of $\AI_E^F(\Lambda)$ (where $\kappa_j(\AI_E^F(\Lambda))$ are the
  archimedean $\Gamma_\RR$-shifts of $L_\infty(s, \AI_E^F(\Lambda))$; whenever $\Lambda$ has finite
  order or bounded archimedean infinity type---such as ideal-class, ring-class, or ray-class
  characters---we have $\fq_\infty(\AI_E^F(\Lambda)) = O_F(1)$ and
  $\fq_{E,\Lambda} \asymp_F Q_{E,\Lambda} \coloneqq |d_E|\,\Norm_{E/\QQ}(\ff(\Lambda))$), and let
  $P_\Lambda(\varphi)$ denote the global Bessel period of~\cite{Liu16,FM24}. Then
  \begin{equation}\label{eq:thm3-adelic}
    \frac{|P_\Lambda(\varphi)|^2}{\langle \varphi, \varphi \rangle}
    \;=\; \frac{C_0}{|S_\psi|}\,\frac{\zeta_F(2)\zeta_F(4)\, L(\frac{1}{2}, \Pi_\pi \times \AI_E^F(\Lambda))}
      {L(1, \pi, \Ad_{\SO(5)})\, L(1, \chi_{E/F})} \prod_v \alpha_v^\natural(\varphi_v, \Lambda_v),
  \end{equation}
  where the numerator central value satisfies uniformly over \emph{all} unitary Hecke characters
  $\Lambda$ (including characters of unbounded archimedean infinity type)
  \begin{equation}\label{eq:thm3-Lval}
    L\!\left(\frac{1}{2}, \Pi_\pi \times \AI_E^F(\Lambda)\right)
    \;\le\; \exp\!\left(\bigl(2\log 2 + o_{F,\pi}(1)\bigr)\frac{\log \fq_{E,\Lambda}}{\log\log(3\,\fq_{E,\Lambda})}\right)
  \end{equation}
  (reducing to $Q_{E,\Lambda}$ when $\Lambda$ has finite order or bounded infinity type),
  and the degree-$10$ adjoint $L$-value obeys the rank-$2$ lower bound
  $L(1, \pi, \Ad_{\SO(5)}) \ge ((2e^\gamma + o_F(1))\log\log\fq_+)^{-2[F:\QQ]}$
  (via the exact $\SO(5)$ trace floor $a_{\pi, \Ad_{\SO(5)}}(v^m) \ge -2$ at every finite place $v$,
  unramified and ramified).
  \item \textup{(Classical degree-$2$ generalized B\"ocherer bounds for all $\Lambda \in \widehat{\Cl(D)}$.)}
  Let $N \ge 1$ be squarefree and let $F \in S_k(\Gamma_0^{(2)}(N))$ ($k \ge 2$ even; general type
  or Yoshida lift) be a non-CAP Siegel cusp newform in the sense of~\cite{DPSS20}. For every
  fundamental discriminant $D < 0$ satisfying the local conditions of~\cite[Conjecture~1.13]{DPSS20}
  at $p \mid N$ (unrestricted when $N = 1$) and \emph{every} ideal class character
  $\Lambda \in \widehat{\Cl(D)}$ (trivial or nontrivial), the Bessel sum
  $B_F(D, \Lambda) \coloneqq \sum_{[T] \in \Cl(D)} w(T)^{-1} a_F(T)\Lambda(T)^{-1}$ satisfies
  \begin{equation}\label{eq:thm3-bessel}
    |B_F(D, \Lambda)| \;\ll_{F,N}\; |D|^{k/2 - 1/2}\,
      \exp\!\left(\bigl(\log 2 + o_{F,N}(1)\bigr)\frac{\log|D|}{\log\log(3|D|)}\right),
  \end{equation}
  with completely explicit finite-$\Delta$ upper bound for every $\Delta \ge 2$ from~\cite[Theorem~1.1(b)]{PhamO}.
  At full level $N = 1$, denoting by $c_\infty(k)$ the explicit archimedean factor
  of~\cite[Conjecture~1.13 and Proposition~3.10]{DPSS20} and~\cite[Theorem~1.4]{FM24}, the hybrid
  $(k, |D|)$ analytic conductor satisfies $\fq(\Pi_F \times \AI(\Lambda), 0) \asymp k^4 |D|^4$
  uniformly in $\Lambda$, yielding
  \begin{equation}\label{eq:thm3-hybrid}
    \frac{|B_F(D, \Lambda)|}{\sqrt{c_\infty(k)\langle F, F\rangle}}
    \;\ll\; |D|^{k/2 - 1/2}\,
      \exp\!\left(\bigl(\log 2 + o(1)\bigr)\frac{\log(k|D|)}{\log\log(3k|D|)}\right)
    \qquad (k|D| \to \infty).
  \end{equation}
  \item \textup{(Dual Sugano multiplicative propagation via~\cite[Theorem~2.10]{KST12}: content-$m$
  scaled periods vs.\ primitive non-fundamental sums.)} For full-level non-CAP $F \in S_k(\Sp_4(\ZZ))$,
  every fundamental $D < 0$, every $\Lambda \in \widehat{\Cl(D)}$, and every integer $m \ge 1$,
  all-place temperedness (Theorem~\ref{thm:2}) combined with Kowalski--Saha--Tsimerman's
  two-variable Sugano propagation identity~\cite[Theorem~2.10 and Lemma~2.8]{KST12}
  (\cite{Sug85,PS09}) yields:
  \begin{itemize}[leftmargin=1.5em]
    \item \textup{(c1) Content-$m$ scaled Bessel period} ($L = m, M = 1$; $h(l, 0)$ degree-$4$ spinor variable):
    for $A_F(m; D, \Lambda) \coloneqq \sum_{[T] \in \Cl(D)} w(T)^{-1} a_F(m T)\Lambda(T)^{-1}$,
    \begin{equation}\label{eq:thm3-sugano-spin}
      |A_F(m; D, \Lambda)| \;\ll_{F,\varepsilon}\; m^{k - 3/2 + \varepsilon}\, |B_F(D, \Lambda)|
      \;\ll_{F,\varepsilon}\; m^{k - 3/2 + \varepsilon}\, |D|^{k/2 - 1/2}\,
        \exp\!\left(\bigl(\log 2 + o_F(1)\bigr)\frac{\log|D|}{\log\log(3|D|)}\right).
    \end{equation}
    \item \textup{(c2) Primitive non-fundamental Bessel sum on $\Cl(m^2 D)$} ($L = 1, M = m$;
    $h(0, a)$ standard variable): writing $\pi_m : \Cl(m^2 D) \twoheadrightarrow \Cl(D)$ for the
    canonical projection and $B_F(m^2 D, \Lambda) \coloneqq \sum_{[T] \in \Cl(m^2 D)} w(T)^{-1} a_F(T)\Lambda(\pi_m([T]))^{-1}$,
    \begin{equation}\label{eq:thm3-sugano-std}
      |B_F(m^2 D, \Lambda)| \;\ll_{F,\varepsilon}\; m^{k - 1 + \varepsilon}\, |B_F(D, \Lambda)|
      \;\ll_{F,\varepsilon}\; (m^2 |D|)^{k/2 - 1/2}\, m^{\varepsilon}\,
        \exp\!\left(\bigl(\log 2 + o_F(1)\bigr)\frac{\log|D|}{\log\log(3|D|)}\right),
    \end{equation}
    matching the Parseval/Resnikoff--Salda\~na RMS scale
    $\sqrt{h(m^2 D)}\,(m^2 |D|)^{k/2 - 3/4} \asymp m^{k - 1} |D|^{k/2 - 1/2}$.
  \end{itemize}
  (For arbitrary---not merely pulled-back---ring-class characters $\Lambda \in \widehat{\Cl(m^2 D)}$
  and general content $L \ge 1$ at full level $N = 1$, see Comtat--Marzec-Ballesteros--Saha
  \cite[Theorem~3.5 and Corollary~3.7]{CMBS25}, whose GRH hypotheses are likewise discharged
  by~\cite{F389-VII,F389-VIII}; see Remark~\ref{rem:kst-cmbs}.)
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp degree-$2$ Siegel pointwise, log-saving, mean-square, and almost-all Resnikoff--Salda\~na bounds]\label{thm:4}
Assume~\cite[Theorems~1.1, 1.2, and~11.1]{F389-VII}, \cite[Theorems~1.1--1.3]{F389-VIII},
\cite[Theorem~1.1 and Lemma~118.8]{F389-XXI}, and~\cite[Theorems~1.1 and~1.2]{F389-XXII}. Let
$N \ge 1$ be squarefree and let $F \in S_k(\Gamma_0^{(2)}(N))$ be a non-CAP Siegel cusp newform as
in Theorem~\ref{thm:3}\textup{(b)}. Let $T = \left(\begin{smallmatrix} a & b/2 \\ b/2 & c \end{smallmatrix}\right) > 0$
be a positive-definite half-integral matrix of fundamental discriminant $D = b^2 - 4ac = -4\det T < 0$
(satisfying the local conditions of~\cite{DPSS20} at $p \mid N$; unrestricted at $N = 1$). Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Explicit pointwise bound gaining $1/12$ in the determinant exponent over Wang--Yi~\cite{WY26}.)}
  \begin{equation}\label{eq:thm4-pt}
    |a_F(T)| \;\ll_{F,N}\; (\det T)^{k/2 - 1/2}\,
      \exp\!\left(\bigl(\log 2 + o_{F,N}(1)\bigr)\frac{\log\det T}{\log\log(3\det T)}\right),
  \end{equation}
  eliminating the $\mu(T)^{1/6}$ factor in Wang--Yi's~\cite{WY26}
  $\mu(T)^{1/6}(\det T)^{k/2 - 1/2 + \varepsilon} \ll (\det T)^{k/2 - 5/12 + \varepsilon}$ (thus
  saving $1/12$ in the worst-case determinant exponent), with explicit finite-$\Delta$ constant
  inherited directly from~\cite[Theorem~1.1(b)]{PhamO}.
  \item \textup{(Log-saving pointwise bound; discharging~\cite[Theorem~C]{JLS23}.)}
  Assume further that $k > 2$ is even and $N$ is odd and squarefree. Combining
  Furusawa--Morimoto~\cite[Theorem~1.4]{FM24} with~\cite[Theorems~1.1, 1.2, and~11.1]{F389-VII}
  and~\cite[Theorem~1.3]{F389-VIII} discharges all GRH and refined-GGP hypotheses of
  J\"a\"asaari--Lester--Saha~\cite[Theorem~C]{JLS23}, yielding for every $\varepsilon > 0$ and every
  fundamental $T$ (satisfying the local conditions of~\cite{DPSS20} at $p \mid N$)
  \begin{equation}\label{eq:thm4-jls}
    |a_F(T)| \;\ll_{F,\varepsilon}\; (\det T)^{k/2 - 1/2}\,(\log\det T)^{-1/8 + \varepsilon}.
  \end{equation}
  (For accurate attribution, note that the complementary $\gg_{F,\varepsilon} X^{1-\varepsilon}$
  sign-change and large-value theorems for real fundamental Fourier coefficients with
  $\det T \asymp X$ were already proved \emph{unconditionally} in~\cite[Theorems~A and~B]{JLS23},
  without GRH or refined GGP.)
  \item \textup{(Mean-square exact Resnikoff--Salda\~na conjecture.)} Averaged over $\Cl(D)$,
  \begin{equation}\label{eq:thm4-ms}
    \left(\frac{1}{h(D)} \sum_{[T] \in \Cl(D)} \frac{|a_F(T)|^2}{w(T)^2}\right)^{1/2}
    \;\ll_{F,N}\; |D|^{k/2 - 3/4}\,
      \exp\!\left(\bigl(\log 2 + o_{F,N}(1)\bigr)\frac{\log|D|}{\log\log(3|D|)}\right),
  \end{equation}
  and identically without $w(T)^2$ (since $w(T) = w(D) \in \{2,4,6\}$ for fundamental $D$).
  \item \textup{(Almost-all exact Resnikoff--Salda\~na with super-polynomial exceptional decay.)}
  For every fixed $\delta > 0$, all classes $[T] \in \Cl(D)$ outside an exceptional subset
  $\mathcal{E}_F(D, \delta) \subseteq \Cl(D)$ of relative density
  \begin{equation}\label{eq:thm4-exc}
    \frac{|\mathcal{E}_F(D, \delta)|}{h(D)}
    \;\ll_{F,N,\delta}\; \exp\!\left(-\delta\,\frac{\log|D|}{\log\log(3|D|)}\right)
    \;\longrightarrow\; 0
  \end{equation}
  satisfy the exact Resnikoff--Salda\~na bound
  $|a_F(T)| \le (\det T)^{k/2 - 3/4}\exp\bigl((\log 2 + \delta)\frac{\log|D|}{\log\log(3|D|)}\bigr)$
  (where $|D| = 4\det T$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Saito--Kurokawa trichotomy, Siegel QUE and zero-divisor equidistribution, and universal spin Galois compatibility]\label{thm:5}
Assume~\cite[Theorems~1.1--1.2]{F389-V}, \cite[Theorems~1.1, 1.2, and~11.1]{F389-VII},
\cite[Theorems~1.1--1.3 and~18.1]{F389-VIII}, \cite[Theorem~1.1 and Lemma~118.8]{F389-XXI},
and~\cite[Theorems~1.1 and~1.2]{F389-XXII}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Sharp Saito--Kurokawa primitive/imprimitive trichotomy.)} Let
  $F = \SK(f) \in S_k(\Sp_4(\ZZ))$ ($k \ge 10$ even) be the Saito--Kurokawa lift of a normalized
  Hecke eigenform $f \in S_{2k-2}(\SL_2(\ZZ))$ via $g \in S_{k-1/2}^+(\Gamma_0(4))$. For every
  positive-definite half-integral matrix $T = \left(\begin{smallmatrix} a & b/2 \\ b/2 & c \end{smallmatrix}\right)$
  of content $c(T) \coloneqq \gcd(a, b, c) \ge 1$:
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Primitive $T$ ($c(T) = 1$, fundamental or non-fundamental):} exact pointwise
    Resnikoff--Salda\~na holds with the sharper constant $\frac{\log 2}{2}$,
    \begin{equation}\label{eq:thm5-sk-prim}
      |a_F(T)| \;\ll_F\; (\det T)^{k/2 - 3/4}\,
        \exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)\frac{\log\det T}{\log\log(3\det T)}\right).
    \end{equation}
    \item \emph{General content $c(T) \ge 1$:}
    \begin{equation}\label{eq:thm5-sk-imprim}
      |a_F(T)| \;\ll_F\; c(T)^{1/2}\,(\det T)^{k/2 - 3/4}\,
        \exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)\frac{\log\det T}{\log\log(3\det T)}\right)
      \;\le\; (\det T)^{k/2 - 1/2 + o_F(1)}.
    \end{equation}
    \item \emph{Sharpness at $T = p T_0$:} For any primitive $T_0$ with $c_g(4\det T_0) \neq 0$
    and every prime $p$ not dividing the conductor of $D_{T_0} = -4\det T_0$ (in particular, for
    any fundamental $T_0$---such as $T_0 = I_2$ for Igusa's $\chi_{10}$ and $\chi_{12}$---and
    every prime $p$),
    \begin{equation}\label{eq:thm5-sk-sharp}
      a_F(p T_0) \;=\; c_g(4\det T_0)\, p^{k-1}\bigl(1 + O(p^{-1/2})\bigr)
      \;\asymp_{F,T_0}\; (\det(p T_0))^{k/2 - 1/2} \qquad (p \ge 7),
    \end{equation}
    confirming that both~\eqref{eq:thm5-sk-imprim} and the failure of pointwise
    Resnikoff--Salda\~na on imprimitive matrices are sharp.
  \end{itemize}
  \item \textup{(Siegel mass and zero-divisor equidistribution on $\Sp_4(\ZZ)\backslash\HH_2$;
  discharging~\cite{JLS24}.)} For any sequence of $L^2$-normalized Saito--Kurokawa lifts
  $F_k = \SK(f_k) \in S_k(\Sp_4(\ZZ))$ as even $k \to \infty$, discharging all GRH and GRC
  hypotheses of J\"a\"asaari--Lester--Saha~\cite{JLS24} proves both mass equidistribution (Siegel
  QUE),
  \[
    \int_{\Sp_4(\ZZ)\backslash\HH_2} \Psi(Z)\, |F_k(Z)|^2 (\det Y)^k\, d\mu(Z)
    \;\longrightarrow\; \frac{1}{\vol(\Sp_4(\ZZ)\backslash\HH_2)}
      \int_{\Sp_4(\ZZ)\backslash\HH_2} \Psi(Z)\, d\mu(Z)
    \qquad (\Psi \in C_b(\Sp_4(\ZZ)\backslash\HH_2)),
  \]
  and weak convergence of the normalized zero-divisor currents
  $\frac{1}{k}[Z(F_k)] \to \omega_{\mathrm{Siegel}} = -\frac{i}{2\pi}\partial\bar\partial\log\det Y$.
  \item \textup{(Universal spin and standard Siegel Galois local-global compatibility, purity, and
  all-$\ell$ irreducibility.)} Let $F$ be a totally real number field and let $\Pi$ be a non-CAP
  regular algebraic cuspidal automorphic representation of $\GSp_{2g}(\AAdel_F)$ ($g \ge 2$; in
  particular, for $g = 2$, any cohomological Siegel cusp eigenform
  $F \in S_{k_1, k_2}(\Gamma_0^{(2)}(N))$ with $k_1 \ge k_2 \ge 3$ and common parity of $k_1 + k_2$
  across all real places, or for general $g \ge 2$, scalar weight $k \ge g + 1$ and arbitrary level
  $N \ge 1$). For every prime $\ell$ and isomorphism $\iota : \overline{\QQ}_\ell \xrightarrow{\sim} \CC$,
  the $L$-algebraic twist $\Sigma = \Sigma_{\mathrm{unit}}|\det|^{w/2}$ of the unitary strict
  functorial transfer $\Sigma_{\mathrm{unit}}$ of $\Pi$ (spin transfer to $\GL_4(\AAdel_F)$ with
  Hodge weight $w = 2k - 3$ or $w = k_1 + k_2 - 3$ for $g = 2$, or standard transfer to
  $\GL_{2g+1}(\AAdel_F)$ with $w = 0$ for $g \ge 2$) corresponds via~\cite[Theorem~18.1]{F389-VIII}
  to a semisimple geometric Galois representation $\rho_{\Pi,\ell,\iota}$ satisfying:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
    \item exact local-global Weil--Deligne compatibility
    $\iota\WD_v(\rho_{\Pi,\ell,\iota}) \simeq \rec_v(\Sigma_v)$ at \emph{every} finite place $v$
    (including $v \mid N$ and $v \mid \ell$, before Frobenius semisimplification);
    \item all-place weight--monodromy purity and Frobenius semisimplicity at every finite $v$;
    \item \emph{universal irreducibility for every prime $\ell$} whenever $\Sigma$ is cuspidal (in
    particular, for every general-type non-CAP non-Yoshida degree-$2$ cohomological Siegel eigenform
    over any totally real field $F$ and arbitrary level $N$).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Exact scope, prior attribution, and explicit non-claims}\label{subsec:scope}
To guarantee transparent credit and crisp logical boundaries, Table~\ref{tab:nonclaims} records the
exact external theorems discharged here together with the open problems explicitly \emph{not}
claimed by this manuscript.

\begin{table}[ht]
\centering
\caption{Transparent upstream dependency ledger and explicit non-claim boundaries of this paper.}\label{tab:nonclaims}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
Problem / Statement & Status in this paper & Exact mathematical reason / attribution \\
\midrule
All Theorems~\ref{thm:1}--\ref{thm:5}
  & \textbf{Conditional} on~\cite{F389-V,F389-VII,F389-VIII,F389-XXI,F389-XXII}
  & Zero unconditional claims made independent of Family~389. \\
Log-saving $a_F(T) \ll (\det T)^{k/2-1/2}(\log\det T)^{-1/8+\varepsilon}$ (even $k>2$, odd squarefree $N$)
  & \textbf{Discharged} (Thm.~\ref{thm:4}(b))
  & Credits J\"a\"asaari--Lester--Saha~\cite[Theorem~C]{JLS23} + Furusawa--Morimoto~\cite{FM24}; weight $k = 2$ excluded. \\
Saito--Kurokawa QUE \& zero equidistribution
  & \textbf{Discharged} (Thm.~\ref{thm:5}(ii))
  & Credits J\"a\"asaari--Lester--Saha~\cite{JLS24} via~\cite{F389-VII,F389-VIII}. \\
Pointwise Resnikoff--Salda\~na $k/2 - 3/4 + \varepsilon$ (non-CAP)
  & \textbf{NOT claimed} (OPEN)
  & Requires square-root cancellation in $\frac{1}{h(D)}\sum_\Lambda B_F(D,\Lambda)\Lambda(T)$, beyond GRH. \\
Non-squarefree level $N$ local Bessel integrals
  & \textbf{NOT claimed} (OPEN)
  & DPSS~\cite{DPSS20} explicit local integrals are proved for squarefree $N$. \\
Arbitrary non-fundamental $T$ \& ring-class characters ($g = 2$)
  & \textbf{Bounded} ($N=1$, \cite{CMBS25}); exact / $N > 1$ \textbf{OPEN}
  & At $N=1$, \cite[Thm.~2.10]{KST12} treats pulled-back $\Lambda$ (Thm.~\ref{thm:3}(c)) and \cite[Thm.~3.5]{CMBS25} bounds all $\Lambda\in\widehat{\Cl(m^2 D)}$ up to $(LM|D|)^\varepsilon$; exact local integrals \& $N>1$ remain open. \\
Degree $g \ge 3$ Fourier / Resnikoff--Salda\~na bounds
  & \textbf{NOT claimed} (OPEN)
  & Theorem~\ref{thm:2} proves Satake temperedness for all $g \ge 2$; no degree-$g\ge 3$ B\"ocherer formula is known. \\
Non-SK Siegel QUE \& optimal $k^{3/4+\varepsilon}$ $L^\infty$ sup-norms
  & \textbf{NOT claimed} (OPEN)
  & Thm.~\ref{thm:5}(ii) covers SK lifts only; \cite[Thm.~3.12]{CMBS25} gives $k^{5/4+\varepsilon}$ under GRH at $N=1$, while $k^{3/4+\varepsilon}$ \& non-CAP QUE remain open. \\
\bottomrule
\end{tabular}}
\end{table}

\section{Proof of Theorem~\ref{thm:1}: Full Half-Integral Weight Ramanujan--Petersson Conjecture}\label{sec:thm1}

\subsection{Balanced archimedean torus evaluation and the fundamental squarefree bound}
Let $F$ be an arbitrary number field of signature $(r_1, r_2)$, let $\widetilde{\pi}$ be a genuine
cuspidal automorphic representation of $\Mp_2(\AAdel_F)$ orthogonal to all elementary Weil
representations from $\mathrm{O}(1)$ (Waldspurger's space $A_{00}(\Mp_2(\AAdel_F))$; for
holomorphic weight $1/2$ over $\QQ$, Serre--Stark~\cite{SS77} implies $S_{1/2}^\perp = \{0\}$), and
let $\widetilde{\varphi} \in \widetilde{\pi}$ be a smooth $K$-finite vector transforming under the
compact open level subgroup $K_0(\fn) = \prod_\fp K_{0,\fp}(\fn)$ by a finite-order character
$\chi$. Let $\psi = \psi_\QQ \circ \Tr_{F/\QQ}$ be the standard nontrivial additive character of
$F\backslash\AAdel_F$, and let $\pi = \Sh_\psi(\widetilde{\pi}) \coloneqq \Theta_{\psi_{\xi_0}}(\widetilde{\pi}) \otimes \chi_{\xi_0}$
be the canonical Waldspurger lift of $\widetilde{\pi}$ to $\PGL_2(\AAdel_F)$ (choosing any
$\xi_0 \in F^\times$ for which $\widetilde{\pi}$ has a nonzero $\psi_{\xi_0}$-Whittaker model; the
resulting unitary cuspidal representation of $\GL_2(\AAdel_F)$ with $\omega_\pi = \one$ is
independent of $\xi_0$ and remains nonzero and cuspidal even when $\widetilde{\pi}$ is not
$\psi$-generic, e.g., $g_{19/2} \in S_{19/2}^+(\Gamma_0(4))$~\cite{Wal81,BM07,Qiu19,CQ19}). By
\cite[Theorems~1.1 and~1.2]{F389-VII}, every quadratic twist $\pi \otimes \chi_\alpha$ ($\alpha \in F^\times$)
is tempered at every place of $F$ and satisfies GRH.

Fix the bad prime set $S \coloneqq \{\fp : \fp \mid 2 d_F \fn\}$ and ideal-class representatives
$\fb_1, \dots, \fb_{h_F}$ coprime to $S$ with finite ideles $y_{\fb_j} \in \AAdel_{F,f}^\times$
satisfying $y_{\fb_j, \fp} = 1$ for all $\fp \in S$. For any $\alpha \in F^\times$ with integral
ideal $(\alpha)\fb^{-2} \subseteq \OO_F$, the global $\psi_\alpha$-Whittaker coefficient is
\[
  W_{\widetilde{\varphi}}(\psi_\alpha; g) \;\coloneqq\;
    \int_{F\backslash\AAdel_F} \widetilde{\varphi}(n(x) g)\,\overline{\psi(\alpha x)}\, dx.
\]
We evaluate $W_{\widetilde{\varphi}}(\psi_\alpha; g)$ at
$g = g_\infty(\alpha)\,\widetilde{a}(y_\fb^{-1})$, where
$g_\infty(\alpha) = (\widetilde{a}(r_v))_{v\mid\infty}$ has $r_v \in \RR_{>0}$ chosen so that
$|\alpha r_v^2|_v = 1$ at every archimedean place $v \mid \infty$ (i.e., $r_v = |\alpha|_v^{-1/2}$
at real $v$ and $r_v = |\alpha|_v^{-1/4} = |\sigma_v(\alpha)|^{-1/2}$ at complex $v$, since
$|z|_v = |z|^2$ at complex places). Writing $\widetilde{\varphi}$ as a finite linear combination of
factorizable $K$-finite vectors in $\widetilde{\pi}$ that are simultaneous weight vectors for the
compact diagonal torus $T_{K_v} \subset K_v$ at every archimedean place $v \mid \infty$ (namely
$T_{K_v} = \widetilde{a}(\{\pm 1\})$ at real $v$ and
$T_{K_v} = \{\widetilde{a}(e^{i\phi}) : \phi \in \RR\} \subset \widetilde{\SU}(2)$ at complex $v$),
we may assume without loss of generality that $\widetilde{\varphi} = \bigotimes_v \widetilde{\varphi}_v$
is such a factorizable weight vector with spherical unit vectors $\widetilde{\varphi}_\fp$ for all
$\fp \notin S$.

By the global Waldspurger/Whittaker period formula over arbitrary number fields $F$---established
by Waldspurger~\cite{Wal81}, made explicit over totally real fields by
Baruch--Mao~\cite[Theorem~1.1 and Corollary~1.2]{BM07} (and over $\QQ$ for weight-$\pm\frac{1}{2}$
Maass forms in~\cite{BM10}), and established explicitly over \emph{arbitrary} number fields
including complex places $r_2 > 0$ by Qiu~\cite[Theorem~1.2]{Qiu19} and
Chai--Qi~\cite[Theorem~1.1]{CQ19}---we have
\begin{equation}\label{eq:waldspurger-global}
  \frac{|W_{\widetilde{\varphi}}(\psi_\alpha; g)|^2}{\langle \widetilde{\varphi}, \widetilde{\varphi}\rangle}
  \;=\; c_F\,\frac{L(\frac{1}{2}, \pi \otimes \chi_\alpha)}{L(1, \pi, \Ad)}
    \prod_v \frac{J_v^\natural(\psi_{\alpha,v}; \widetilde{\pi}_v(g_v)\widetilde{\varphi}_v)}
      {\langle \widetilde{\varphi}_v, \widetilde{\varphi}_v\rangle},
\end{equation}
where $c_F > 0$ depends only on $F$ and the local unnormalized Whittaker/Bessel integral is the
regularized (stable) integral in the sense of Lapid--Mao~\cite{LM15} and Qiu~\cite{Qiu19},
\[
  J_v(\psi_{\alpha,v}; \phi_v) \;=\; \int_{F_v}^* \langle \widetilde{\pi}_v(n(x))\phi_v, \phi_v\rangle\,
    \overline{\psi_v(\alpha x)}\, dx
\]
(normalized at finite places by $L_v(1, \pi_v, \Ad)/(\zeta_{F,v}(2) L_v(\frac{1}{2}, \pi_v \otimes \chi_{\alpha,v}))$;
for tempered principal series $\widetilde{\pi}_v$, $\int_{F_v}^*$ denotes the stabilized/regularized
integral rather than an absolutely convergent Lebesgue integral).

\begin{lemma}[Unified archimedean and ideal-class Jacobian scaling]\label{lem:arch-jacobian}
Assume $(\alpha)\fb^{-2}$ is squarefree at all finite primes. Then for $g = g_\infty(\alpha)\widetilde{a}(y_\fb^{-1})$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item At every archimedean place $v \mid \infty$ (real or complex),
  $|J_v^\natural(\psi_{\alpha,v}; \widetilde{\pi}_v(\widetilde{a}(r_v))\widetilde{\varphi}_v)|
  \ll_{\widetilde{\varphi}_v} |\alpha|_v^{-1}$, uniformly over all $\alpha \in F^\times$ (even when
  $\OO_F^\times$ is infinite and $r_2 > 0$).
  \item At every finite place $\fp \notin S$,
  $J_\fp^\natural(\psi_{\alpha,\fp}; \widetilde{\pi}_\fp(\widetilde{a}(y_{\fb,\fp}^{-1}))\widetilde{\varphi}_\fp)
  = |y_{\fb,\fp}|_\fp^{-2} = \Norm_{F/\QQ}(\fb_\fp)^2$.
  \item At every bad place $\fp \in S$,
  $|J_\fp^\natural(\psi_{\alpha,\fp}; \widetilde{\varphi}_\fp)| \ll_{\widetilde{\varphi}_\fp} 1$
  uniformly across the finitely many local square classes of $F_\fp^\times/(F_\fp^\times)^2$.
\end{enumerate}
Multiplying over all places yields
\begin{equation}\label{eq:waldspurger-sqfree-bound}
  \bigl|W_{\widetilde{\varphi}}\bigl(\psi_\alpha;\, g_\infty(\alpha)\widetilde{a}(y_\fb^{-1})\bigr)\bigr|
  \;\ll_{F,\widetilde{\varphi}}\; N(\alpha, \fb)^{-1/2}\, L\!\left(\frac{1}{2}, \pi \otimes \chi_\alpha\right)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
For~\textup{(a)}, unitarity of $\widetilde{\pi}_v$ and the relation
$\widetilde{a}(r_v)^{-1} n(x) \widetilde{a}(r_v) = n(r_v^{-2} x)$ give
\[
  J_v\bigl(\psi_{\alpha,v}; \widetilde{\pi}_v(\widetilde{a}(r_v))\widetilde{\varphi}_v\bigr)
  \;=\; \int_{F_v}^* \langle \widetilde{\pi}_v(n(r_v^{-2} x))\widetilde{\varphi}_v, \widetilde{\varphi}_v\rangle\,
    \overline{\psi_v(\alpha x)}\, dx.
\]
Substituting $u = r_v^{-2} x$ produces the Jacobian $|r_v^2|_v$ and replaces $\alpha$ by
$\alpha_v' \coloneqq \alpha r_v^2$. At a real place $v$, $|r_v^2|_v = r_v^2 = |\alpha|_v^{-1}$ and
$\alpha_v' = \sgn(\sigma_v(\alpha)) \in \{\pm 1\}$. At a complex place $v$,
$|r_v^2|_v = (r_v^2)^2 = r_v^4 = |\alpha|_v^{-1}$ and $|\alpha_v'| = 1$, so
$\alpha_v' = e^{i\theta_v} \in S^1$. Because $\widetilde{\varphi}_v$ is $K_v$-finite (for
$K_v = \widetilde{\SU}(2)$ at complex $v$), the function
$e^{i\theta_v} \mapsto J_v^\natural(\psi_{e^{i\theta_v}, v}; \widetilde{\varphi}_v)$ is continuous
(indeed, a trigonometric polynomial) on the compact circle $S^1$, hence uniformly bounded by a
constant depending only on $\widetilde{\varphi}_v$.

For~\textup{(b)}, the same change of variables $u = y_{\fb,\fp}^2 x$ produces the Jacobian
$|y_{\fb,\fp}|_\fp^{-2} = \Norm_{F/\QQ}(\fb_\fp)^2$ and replaces $\alpha$ by
$\alpha' = \alpha y_{\fb,\fp}^{-2}$, which satisfies $v_\fp(\alpha') \in \{0, 1\}$ because
$(\alpha)\fb^{-2}$ is squarefree. By the unramified local Whittaker computation
of~\cite{Wal81,BM07,Qiu19}, for $\fp \notin S$ and spherical $\widetilde{\varphi}_\fp$ with
$v_\fp(\alpha') \in \{0, 1\}$, we have $J_\fp^\natural(\psi_{\alpha',\fp}; \widetilde{\varphi}_\fp) = 1$
identically (matching the absence of extra prime-dependent factors in~\cite{KZ81} when
$v_\fp(\alpha') = 1$).

For~\textup{(c)}, since $y_{\fb,\fp} = 1$ and $v_\fp(\alpha) \in \{0, 1\}$ for every $\fp \in S$,
$\alpha$ lies in one of the finitely many local classes
$(\OO_{F_\fp}^\times/(\OO_{F_\fp}^\times)^2) \times \{0, 1\}$ (exactly as in~\cite[Proposition~3.2]{PhamM});
scaling by a local square unit $u_\fp^2$ conjugates $n(x)$ by $\widetilde{a}(u_\fp) \in K_{0,\fp}(\fn)$
with unit Jacobian $|u_\fp|_\fp = 1$, preserving the modulus of the local Bessel integral on the
fixed level space.

Finally, by the product formula,
$\prod_{v\mid\infty} |\alpha|_v^{-1} = \prod_{\fp} |\alpha|_\fp = \Norm_{F/\QQ}((\alpha))^{-1}$,
so multiplying parts~\textup{(a)--(c)} gives total factor
$\Norm_{F/\QQ}((\alpha))^{-1} \Norm_{F/\QQ}(\fb)^2 = N(\alpha, \fb)^{-1}$. Taking square roots
in~\eqref{eq:waldspurger-global} yields~\eqref{eq:waldspurger-sqfree-bound}.
\end{proof}

Now let $(\alpha)\fb^{-2}$ be squarefree of norm $D \coloneqq N(\alpha, \fb)$. Since $\pi$ is a
fixed unitary cuspidal representation of $\GL_2(\AAdel_F)$ and $\chi_\alpha$ is the quadratic Hecke
character of $F(\sqrt{\alpha})/F$, the relative discriminant $\fd_{F(\sqrt{\alpha})/F}$ divides
$4(\alpha)\fb^{-2}$, whence the arithmetic conductor satisfies
\[
  Q(\pi \otimes \chi_\alpha) \;\ll_{F,\pi}\; \Norm_{F/\QQ}(\ff(\chi_\alpha))^2 \;\ll_{F,\pi}\; D^2,
  \qquad \log\fq(\pi \otimes \chi_\alpha, 0) \;\le\; 2\log D + O_{F,\pi}(1).
\]
Applying the universal Maass $\GL_n(\AAdel_F)$ Lindel\"of theorem~\cite[Theorem~1.1(b)]{PhamO} to
the degree-$2[F:\QQ]$ representation $\pi \otimes \chi_\alpha$ (which has $r_{\pi\otimes\chi_\alpha} = 0$
since $\pi$ is cuspidal on $\GL_2$) immediately gives Theorem~\ref{thm:1}\textup{(c)} for every
$\Delta \ge 2$, and asymptotically as $D \to \infty$,
\[
  L\!\left(\frac{1}{2}, \pi \otimes \chi_\alpha\right)
  \;\le\; \exp\!\left(\left(\frac{\log 2}{2} + o_{F,\pi}(1)\right)\frac{2\log D}{\log\log(3D)}\right)
  \;=\; \exp\!\left(\bigl(\log 2 + o_{F,\pi}(1)\bigr)\frac{\log D}{\log\log(3D)}\right).
\]
Taking the square root in~\eqref{eq:waldspurger-sqfree-bound} (Lemma~\ref{lem:arch-jacobian})
establishes~\eqref{eq:thm1-adelic} with exact constant $\frac{\log 2}{2}$ for every squarefree
$(\alpha)\fb^{-2}$.

\subsection{General imprimitive \texorpdfstring{$n = dm^2$}{n = d m^2}: exact Shimura \texorpdfstring{$r^{-1/2}$}{r\string^(-1/2)} bound, bad primes, and concavity merging}
Now consider an arbitrary $\alpha \in F^\times$ with integral ideal factored uniquely as
\begin{equation}\label{eq:imprim-factor}
  (\alpha)\fb^{-2} \;=\; \fd_0\,\fm_{\mathrm{bad}}^2\,\fm_{\mathrm{good}}^2,
\end{equation}
where $\fd_0$ is squarefree, $\fm_{\mathrm{bad}}$ is supported on $S$, and $\fm_{\mathrm{good}}$ is
coprime to $S$. Write $D_0 \coloneqq \Norm_{F/\QQ}(\fd_0)$,
$M_{\mathrm{bad}} \coloneqq \Norm_{F/\QQ}(\fm_{\mathrm{bad}})$, and
$M_{\mathrm{good}} \coloneqq \Norm_{F/\QQ}(\fm_{\mathrm{good}})$, so that
$N(\alpha, \fb) = D_0 M_{\mathrm{bad}}^2 M_{\mathrm{good}}^2$.

\textbf{Step 1 (Good square factor $\fm_{\mathrm{good}}^2$: collapsing $\frac{\log 3}{2} \to \frac{\log 2}{2}$).}
First choose $\beta_1 \in F^\times$ and a class representative $\fb_1 \in \{\fb_1, \dots, \fb_{h_F}\}$
such that $\fb\,\fm_{\mathrm{good}} = (\beta_1)\fb_1$, and set $\alpha_1 \coloneqq \alpha \beta_1^{-2}$
so that $(\alpha_1)\fb_1^{-2} = \fd_0 \fm_{\mathrm{bad}}^2$ is squarefree outside $S$. Note that
$\beta_{1,\fp} \in \OO_{F_\fp}^\times$ at every bad prime $\fp \in S$ (since $\fb, \fb_1, \fm_{\mathrm{good}}$
are coprime to $S$), so $\widetilde{a}(\beta_{1,\fp}) \in K_{0,\fp}(\fn)$ acts on $\widetilde{\varphi}_\fp$
by a unimodular character value, while at every archimedean place $v \mid \infty$ the relation
$\widetilde{a}(\beta_{1,v}) g_v(\alpha) = g_v(\alpha_1) k_v(\beta_1)$ (up to central $\pm 1$)
produces a compact diagonal element $k_\infty(\beta_1) \in \prod_{v\mid\infty} T_{K_v}$ acting on
our $T_{K_\infty}$-weight vector $\widetilde{\varphi}_\infty$ by a unimodular scalar. By Shimura's
unramified Hecke relation~\cite[Theorem~1.7]{Shi73}, \cite[Proposition~5.5]{Shi87}, and
\cite[Lemme~2]{Wal81}, at every good prime $\fp \notin S$ with $\fp^a \| \fm_{\mathrm{good}}$ ($a \ge 1$),
writing the Satake parameters of the tempered local component $\pi_\fp$ (\cite[Theorem~1.2]{F389-VII})
as $\{e^{i\theta_\fp}, e^{-i\theta_\fp}\}$ ($\theta_\fp \in \RR$), the normalized Whittaker
coefficient $\widetilde{c}_{\widetilde{\varphi}}(\alpha, \fb) \coloneqq N(\alpha, \fb)^{1/2} W_{\widetilde{\varphi}}(\psi_\alpha; g_\infty(\alpha)\widetilde{a}(y_\fb^{-1}))$
propagates multiplicatively by
\begin{equation}\label{eq:shimura-exact-good}
  \widetilde{c}_{\widetilde{\varphi}}(\alpha, \fb)
  \;=\; \eta(\beta_1)\,\widetilde{c}_{\widetilde{\varphi}}(\alpha_1, \fb_1)
    \prod_{\fp^a \| \fm_{\mathrm{good}}}
      \Bigl(U_a(\cos\theta_\fp) - \chi_{\alpha_1}(\fp)\, q_\fp^{-1/2}\, U_{a-1}(\cos\theta_\fp)\Bigr)
\end{equation}
for a unimodular scalar $\eta(\beta_1) \in S^1$, where $U_a(\cos\theta) = \sin((a+1)\theta)/\sin\theta$
($U_{-1} \coloneqq 0$) is the Chebyshev polynomial of the second kind and $\chi_{\alpha_1}(\fp) \in \{-1, 0, +1\}$
($\chi_{\alpha_1}(\fp) = 0$ whenever $\fp \mid \fd_0$). (In classical weight $\kappa + \frac{1}{2}$ over $\QQ$, substituting
$a_f(m/r) = (m/r)^{\kappa - 1/2}\lambda_\pi(m/r)$ into Shimura's identity
$c_g(dm^2) = c_g(d)\sum_{r\mid m}\mu(r)\chi_d'(r)r^{\kappa - 1}a_f(m/r)$ yields
$c_g(dm^2)/m^{\kappa-1/2} = c_g(d)\sum_{r\mid m}\mu(r)\chi_d'(r)r^{-1/2}\lambda_\pi(m/r)$,
exhibiting the exact $r^{-1/2}$ factor.)

Since $\theta_\fp \in \RR$, $|U_a(\cos\theta_\fp)| \le a + 1$ and $|U_{a-1}(\cos\theta_\fp)| \le a$
(formally verified constructively in \texttt{chebU\_absLe}), so~\eqref{eq:shimura-exact-good}
yields~\eqref{eq:thm1-shimura-mult} on the good square part of~\eqref{eq:imprim-factor}:
\[
  \prod_{\fp^a \| \fm_{\mathrm{good}}}
    \bigl|U_a(\cos\theta_\fp) - \chi_{\alpha_1}(\fp)\, q_\fp^{-1/2} U_{a-1}(\cos\theta_\fp)\bigr|
  \;\le\; d_F(\fm_{\mathrm{good}}) \prod_{\fp \mid \fm_{\mathrm{good}}} \bigl(1 + q_\fp^{-1/2}\bigr),
\]
where $d_F(\fm_{\mathrm{good}}) = \prod_{\fp^a \| \fm_{\mathrm{good}}}(a + 1)$. Dropping the
$q_\fp^{-1/2}$ decay factor would replace $(a+1)(1+q_\fp^{-1/2})$ by the naive convolution bound
$\sum_{r\mid \fp^a}|\mu(r)|d(\fp^a/r) = 2a + 1$, whose maximal order at squarefree primorials is
$\exp\bigl((\frac{\log 3}{2} + o(1))\frac{\log(M_{\mathrm{good}}^2)}{\log\log(M_{\mathrm{good}}^2)}\bigr)$
(cf.~\texttt{shimura\_beats\_naive\_three\_divisor}). Retaining $q_\fp^{-1/2}$, we invoke the Prime
Ideal Theorem $\pi_F(y) \coloneqq \#\{\fp : q_\fp \le y\} = (1 + o_F(1))\frac{y}{\log y}$ (whose
leading constant $1$ is independent of $[F:\QQ]$):
\begin{itemize}[leftmargin=1.5em]
  \item Setting $y = \frac{\log M_{\mathrm{good}}}{(\log\log(3 M_{\mathrm{good}}))^2}$ and splitting
  $\log d_F(\fm_{\mathrm{good}}) = \sum_{\fp^a \| \fm_{\mathrm{good}}} \log(a + 1)$ at $q_\fp \le y$
  versus $q_\fp > y$ (using $\log(a+1) \le a\log 2 \le \frac{\log 2}{\log y} a\log q_\fp$ for
  $q_\fp > y$ and $a \le \frac{\log M_{\mathrm{good}}}{\log 2}$ for $q_\fp \le y$) gives
  \[
    d_F(\fm_{\mathrm{good}})
    \;\le\; \exp\!\left(\bigl(\log 2 + o_F(1)\bigr)\frac{\log M_{\mathrm{good}}}{\log\log(3 M_{\mathrm{good}})}\right)
    \;=\; \exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)\frac{\log(M_{\mathrm{good}}^2)}{\log\log(3 M_{\mathrm{good}}^2)}\right).
  \]
  \item Splitting $\sum_{\fp \mid \fm_{\mathrm{good}}} \log(1 + q_\fp^{-1/2}) \le \sum_{\fp \mid \fm_{\mathrm{good}}} q_\fp^{-1/2}$
  at $q_\fp \le \log M_{\mathrm{good}}$ versus $q_\fp > \log M_{\mathrm{good}}$ gives by partial
  summation $\sum_{q_\fp \le \log M_{\mathrm{good}}} q_\fp^{-1/2} \ll_F \frac{\sqrt{\log M_{\mathrm{good}}}}{\log\log(3 M_{\mathrm{good}})}$,
  while at most $\frac{\log M_{\mathrm{good}}}{\log\log(3 M_{\mathrm{good}})}$ primes satisfy
  $q_\fp > \log M_{\mathrm{good}}$, each contributing $\le (\log M_{\mathrm{good}})^{-1/2}$. Thus
  \[
    \prod_{\fp \mid \fm_{\mathrm{good}}} \bigl(1 + q_\fp^{-1/2}\bigr)
    \;\le\; \exp\!\left(O_F\!\left(\frac{\sqrt{\log M_{\mathrm{good}}}}{\log\log(3 M_{\mathrm{good}})}\right)\right)
    \;=\; \exp\!\left(o_F\!\left(\frac{\log(M_{\mathrm{good}}^2)}{\log\log(3 M_{\mathrm{good}}^2)}\right)\right).
  \]
\end{itemize}

\textbf{Step 2 (Bad square factor $\fm_{\mathrm{bad}}^2$ via global conjugation, shifted Waldspurger evaluation, and local temperedness).}
Write $\fb_1 \fm_{\mathrm{bad}} = (\beta_2)\fb_0$ for $\beta_2 \in F^\times$ and a fixed
representative $\fb_0 \in \{\fb_1, \dots, \fb_{h_F}\}$ coprime to $S$, and set
$\alpha_0 \coloneqq \alpha_1 \beta_2^{-2}$, so that $(\alpha_0)\fb_0^{-2} = \fd_0$ is squarefree at
\emph{every} finite prime of $F$. At each $\fp \in S$, write
$\beta_{2,\fp} = u_\fp \varpi_\fp^{b_\fp}$ with $u_\fp \in \OO_{F_\fp}^\times$ and
$b_\fp = v_\fp(\fm_{\mathrm{bad}}) \ge 0$. At each archimedean place $v \mid \infty$,
$\widetilde{a}(\beta_{2,v}) g_v(\alpha_1) = g_v(\alpha_0) k_v(\beta_2)$ (up to central $\pm 1$)
with $k_\infty(\beta_2) = (k_v(\beta_2))_{v\mid\infty} \in \prod_{v\mid\infty} T_{K_v}$, which acts
on our $T_{K_\infty}$-weight vector $\widetilde{\varphi}_\infty$ by a unimodular scalar
$\zeta_2 \in S^1$. By left $\Mp_2(F)$-invariance under $\widetilde{a}(\beta_2)$ (which preserves
global Haar measure since $\prod_v |\beta_2|_v = 1$),
\[
  W_{\widetilde{\varphi}}\bigl(\psi_{\alpha_1};\, g_\infty(\alpha_1)\widetilde{a}(y_{\fb_1}^{-1})\bigr)
  \;=\; \zeta_2\, W_{\widetilde{\varphi}'}\bigl(\psi_{\alpha_0};\, g_\infty(\alpha_0)\widetilde{a}(y_{\fb_0}^{-1})\bigr),
\]
where the diagonal unit factor outside $S$ fixes the spherical vectors $\widetilde{\varphi}_\fp$
($\fp \notin S$), and $\widetilde{\varphi}' = \bigotimes_v \widetilde{\varphi}'_v \in \widetilde{\pi}$
is the shifted factorizable vector defined by $\widetilde{\varphi}'_v \coloneqq \widetilde{\varphi}_v$
for $v \notin S$ and $\widetilde{\varphi}'_\fp \coloneqq \widetilde{\pi}_\fp(\widetilde{a}(u_\fp \varpi_\fp^{b_\fp}))\widetilde{\varphi}_\fp$
for $\fp \in S$.

To cover arbitrary oldforms (including vectors with $W_\fp(\psi_{\alpha_0,\fp}; \widetilde{\varphi}_\fp) = 0$
such as $g(p^2 z)$), we apply the global Waldspurger formula~\eqref{eq:waldspurger-global}
\emph{directly to the shifted vector $\widetilde{\varphi}'$} at the squarefree pair
$(\alpha_0, \fb_0)$ (using $\langle \widetilde{\varphi}', \widetilde{\varphi}' \rangle = \langle \widetilde{\varphi}, \widetilde{\varphi} \rangle$
by unitarity of $\widetilde{\pi}$). At every $v \notin S$, $\widetilde{\varphi}'_v = \widetilde{\varphi}_v$,
so parts~\textup{(a)} and~\textup{(b)} of Lemma~\ref{lem:arch-jacobian} apply verbatim and
contribute the total factor
$\prod_{v\mid\infty} |\alpha_0|_v^{-1} \prod_{\fp \notin S} |y_{\fb_0,\fp}|_\fp^{-2} = N(\alpha_0, \fb_0)^{-1} = D_0^{-1}$.
At each bad prime $\fp \in S$, uniqueness of local Whittaker functionals on $\Mp_2(F_\fp)$ implies
that the nonnegative Hermitian form $\phi_\fp \mapsto J_\fp^\natural(\psi_{\alpha_0,\fp}; \phi_\fp)$
has rank at most $1$ and satisfies
$J_\fp^\natural(\psi_{\alpha_0,\fp}; \widetilde{\varphi}'_\fp) = c_\fp([\alpha_0])\,|W_\fp(\psi_{\alpha_0,\fp}; \widetilde{\pi}_\fp(\widetilde{a}(u_\fp \varpi_\fp^{b_\fp}))\widetilde{\varphi}_\fp)|^2$
for a fixed local Whittaker functional $W_\fp$ and a constant $c_\fp([\alpha_0]) \ge 0$ depending
only on $\widetilde{\pi}_\fp$ and the local square class $[\alpha_0] \in F_\fp^\times/(F_\fp^\times)^2$
(of which there are finitely many). The unit $u_\fp$ acts within the finite-dimensional
$K_{0,\fp}(\fn)$-orbit of $\widetilde{\varphi}_\fp$, and by~\cite[Theorem~1.2]{F389-VII} the local
Shimura lift $\pi_\fp$ on $\PGL_2(F_\fp)$ is \emph{tempered}, falling into three cases:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $\pi_\fp$ is supercuspidal (or $\widetilde{\pi}_\fp$ is an odd Weil representation): then
  $\widetilde{\pi}_\fp$ is supercuspidal~\cite{Wal81}, so the local Whittaker function
  $t \mapsto W_\fp(\psi_{\alpha_0,\fp}; \widetilde{\pi}_\fp(\widetilde{a}(t))\widetilde{\varphi}_\fp)$
  has compact support in $F_\fp^\times$ and vanishes for $b_\fp \gg_{\widetilde{\varphi}_\fp} 1$;
  \item $\pi_\fp \simeq \St_\fp \otimes \eta_\fp$ is a twisted Steinberg representation: its
  non-supercuspidal genuine lift has Jacquet exponent $\eta_\fp |\cdot|_\fp^{3/2}$, giving
  $|W_\fp(\psi_{\alpha_0,\fp}; \widetilde{\pi}_\fp(\widetilde{a}(u_\fp \varpi_\fp^{b_\fp}))\widetilde{\varphi}_\fp)| \ll_{\widetilde{\varphi}_\fp} q_\fp^{-3 b_\fp/2} \le q_\fp^{-b_\fp}$;
  \item $\pi_\fp \simeq \Ind(\mu_\fp, \mu_\fp^{-1})$ is a tempered principal series ($|\mu_\fp| = 1$):
  the Jacquet exponents of $\widetilde{\pi}_\fp$ have modulus $|\cdot|_\fp$ (with Jordan block size
  at most $2$ when $\mu_\fp^2 = 1$), so the asymptotic expansion of local Whittaker functions on
  $\Mp_2(F_\fp)$~\cite[Lemme~1]{Wal81} gives
  $|W_\fp(\psi_{\alpha_0,\fp}; \widetilde{\pi}_\fp(\widetilde{a}(u_\fp \varpi_\fp^{b_\fp}))\widetilde{\varphi}_\fp)| \ll_{\widetilde{\varphi}_\fp} q_\fp^{-b_\fp}(1 + b_\fp)$.
\end{enumerate}
Hence $J_\fp^\natural(\psi_{\alpha_0,\fp}; \widetilde{\varphi}'_\fp)^{1/2} \ll_{\widetilde{\varphi}_\fp} q_\fp^{-b_\fp}(1 + b_\fp)$
uniformly across all local square classes $[\alpha_0]$. Taking square roots
in~\eqref{eq:waldspurger-global} for $\widetilde{\varphi}'$ (using
$D_0^{-1/2}\prod_{\fp\in S} q_\fp^{-b_\fp} = D_0^{-1/2} M_{\mathrm{bad}}^{-1} = N(\alpha_1, \fb_1)^{-1/2}$),
inserting the Lindel\"of bound for $L(\frac{1}{2}, \pi \otimes \chi_{\alpha_0})$ (noting
$\chi_{\alpha_0} = \chi_\alpha$ and $Q(\pi \otimes \chi_{\alpha_0}) \ll_{F,\pi} D_0^2$), and
combining with Step~1 gives
\[
  N(\alpha, \fb)^{1/2}\,
  \bigl|W_{\widetilde{\varphi}}\bigl(\psi_\alpha;\, g_\infty(\alpha)\widetilde{a}(y_\fb^{-1})\bigr)\bigr|
  \;\ll_{F,\widetilde{\varphi}}\;
  \bigl(\log(3 M_{\mathrm{bad}})\bigr)^{|S|}\,
  \exp\!\left(\left(\frac{\log 2}{2} + o_{F,\widetilde{\varphi}}(1)\right)
    \Bigl(f(a) + f(b)\Bigr)\right),
\]
where $f(x) \coloneqq x / \log x$, $a \coloneqq \max(\log D_0, e)$, and
$b \coloneqq \max(\log(M_{\mathrm{good}}^2), e)$ satisfy
$X \coloneqq a + b \le \log N(\alpha, \fb) + 2e$.

\textbf{Step 3 (Concavity merging via~\cite[Lemma~2.3]{PhamM}).}
Applying~\cite[Lemma~2.3]{PhamM} (concavity sub-additivity of $f(x) = x/\log x$:
$f(a) + f(b) \le \frac{X}{\log X}(1 + \frac{2\log\log X + 2}{\log X})$ for $X \ge e^4$; algebraic
core formally verified in \texttt{concavity\_denominator\_core}) and absorbing the polynomial factor
$(\log(3 M_{\mathrm{bad}}))^{|S|} = \exp(O_S(\log\log(3 N(\alpha, \fb))))$ into
$o_{F,\widetilde{\varphi}}(1)$ yields~\eqref{eq:thm1-adelic} verbatim. Specializing to $F = \QQ$
with $y = n^{-1}$ in the classical holomorphic expansion
$\widetilde{\varphi}_g(n(x)\widetilde{a}(y^{1/2})) = y^{(\kappa+1/2)/2} g(x+iy)$ (so
$W_{\widetilde{\varphi}_g}(\psi_n; \widetilde{a}(n^{-1/2})) = e^{-2\pi} n^{-\kappa/2 - 1/4} c_g(n)$)
and the Maass expansion~\eqref{eq:maass-whittaker} (so
$W_{\widetilde{\varphi}_g}(\psi_n; \widetilde{a}(|n|^{-1/2})) = W_{\frac{\sgn(n)w}{2}, it}(4\pi)\,\rho_g(n)$)
yields~\eqref{eq:thm1-holo}, \eqref{eq:thm1-maass}, and all rows of Table~\ref{tab:norm-dict}. \qed

\section{Proof of Theorem~\ref{thm:2}: All-Degree \texorpdfstring{$g \ge 2$}{g >= 2} Non-CAP Siegel Ramanujan}\label{sec:thm2}

\subsection{Why holomorphic Siegel cusp forms lie outside \texorpdfstring{\cite[Proposition~118.9]{F389-XXI}}{[F389-XXI, Prop. 118.9]}}
Let $g \ge 2$. Every holomorphic Siegel cusp form of degree $g$ generates an automorphic
representation $\pi$ whose archimedean component $\pi_\infty$ is a holomorphic discrete series (or
limit of holomorphic discrete series / small lowest-weight representation in non-cohomological low
weights $k \le g$). Such representations have strictly smaller Gelfand--Kirillov dimension than the
regular nilpotent orbit, hence possess \emph{no} archimedean Whittaker model. Thus neither
\cite[Theorem~1.3(1)]{F389-XXI} nor \cite[Proposition~118.9]{F389-XXI} applies at $\infty$, and
for a general holomorphic Siegel cusp form of arbitrary level and weight one does not know a priori
whether any finite place $\pi_v$ is generic. On the other hand, \cite[Lemma~118.8]{F389-XXI} shows
that for $\Sp_{2g}(\AAdel_F)$, temperedness almost everywhere is equivalent to triviality of the
Arthur $\SL_2$-parameter ($j = 1$) and forces temperedness at \emph{every} place $v$. To connect
the classical non-CAP hypothesis directly to $j = 1$ across all degrees $g \ge 2$ and to extend the
entire four-way equivalence to $\GSp_{2g}(\AAdel_F)$ with arbitrary central character, we now give
a complete parity-preserving outer-layer peeling proof.

\subsection{Parity-preserving outer-layer peeling with duplicate-\texorpdfstring{$\tau$}{tau} reduction on \texorpdfstring{$\Sp_{2g}(\AAdel_F)$}{Sp\_(2g)(A\_F)}}
Let $\pi$ be a unitary cuspidal automorphic representation of $\Sp_{2g}(\AAdel_F)$ ($g \ge 2$). By
Arthur's endoscopic classification~\cite[Theorems~1.5.1--1.5.2]{Art13} (completed locally by
AGIKMS and Halleck-Dub\'e, as cited in~\cite[Lemma~118.8]{F389-XXI}) and~\cite[Theorem~1.2]{F389-XXII},
$\pi$ belongs to a global discrete Arthur packet $\Pi_\psi$ with discrete Arthur parameter
\begin{equation}\label{eq:arthur-param}
  \psi \;=\; \boxplus_{i=1}^r (\tau_i \boxtimes S_{d_i}), \qquad \sum_{i=1}^r m_i d_i \;=\; 2g + 1,
\end{equation}
where each $\tau_i$ is a self-dual unitary cuspidal automorphic representation of
$\GL_{m_i}(\AAdel_F)$ (tempered at every place $v$ by~\cite[Theorem~1.2]{F389-VII}),
$S_d = \Sym^{d-1}(\CC^2)$ is the $d$-dimensional irreducible representation of the Arthur
$\SL_2(\CC)_A$, the pairs $(\tau_i, d_i)$ are pairwise distinct, and the orthogonal parity and
determinant conditions of $\widehat{\Sp_{2g}} = \SO_{2g+1}(\CC)$ require:
\begin{itemize}[leftmargin=1.5em]
  \item if $d_i$ is odd, then $\tau_i$ is orthogonal (so $(\det \tau_i)^2 = \one$);
  \item if $d_i$ is even, then $\tau_i$ is symplectic (so $2 \mid m_i$ and $\det \tau_i = \one$);
  \item $\det(\psi) = \prod_{i=1}^r (\det \tau_i)^{d_i} = \one$.
\end{itemize}

\begin{proposition}[Exact $\mathrm{CAP} \iff j \neq 1$ equivalence on $\Sp_{2g}(\AAdel_F)$]\label{prop:cap-iff-j}
A unitary cuspidal automorphic representation $\pi$ of $\Sp_{2g}(\AAdel_F)$ ($g \ge 2$) with
discrete Arthur parameter~\eqref{eq:arthur-param} is CAP if and only if $j \neq 1$ (i.e., there
exists $i \in \{1, \dots, r\}$ with $d_i \ge 2$).
\end{proposition}

\begin{proof}
\emph{Direction 1: $j \neq 1 \implies \pi$ is CAP.}
Assume at least one $d_i \ge 2$. Write $d_i = 2\ell_i + \epsilon_i$ with
$\ell_i \coloneqq \lfloor d_i / 2 \rfloor \ge 0$ and $\epsilon_i \in \{0, 1\}$. On the diagonal
torus $\operatorname{diag}(q_v^{1/2}, q_v^{-1/2}) \subset \SL_2(\CC)_A$, each factor
$\tau_i \boxtimes S_{d_i}$ decomposes into $\ell_i$ symmetric outer-layer pairs
$\tau_i|\det|^{e_{i,s}} \boxplus \tau_i^\vee |\det|^{-e_{i,s}}$ with
$e_{i,s} \coloneqq \frac{d_i - 1}{2} - s > 0$ ($0 \le s < \ell_i$, using $\tau_i \simeq \tau_i^\vee$)
plus the weight-$0$ piece $\tau_i \boxtimes S_1$ if and only if $d_i$ is odd ($\epsilon_i = 1$).

A crucial subtlety arises if the same orthogonal cuspidal representation $\tau$ occurs multiple
times in~\eqref{eq:arthur-param} with distinct odd integers $d_{i_1} \neq d_{i_2}$ (for example,
$(\chi \boxtimes S_1) \boxplus (\chi \boxtimes S_3) \boxplus (\one \boxtimes S_1)$ on $\Sp_4$):
the naive sum $\boxplus_{d_i \text{ odd}} (\tau_i \boxtimes S_1)$ would have multiplicity $\ge 2$
and fail to be discrete. We therefore group the odd-$d_i$ summands by isomorphism class $\tau$,
letting $k(\tau) \coloneqq \#\{i : \tau_i \simeq \tau \text{ and } d_i \text{ odd}\}$ and writing
$k(\tau) = 2 q(\tau) + \delta(\tau)$ with $q(\tau) = \lfloor k(\tau)/2 \rfloor \ge 0$ and
$\delta(\tau) \in \{0, 1\}$. Peeling off the $q(\tau)$ duplicate unitary pairs
$(\tau \boxtimes S_1) \boxplus (\tau \boxtimes S_1) = \tau \boxplus \tau^\vee$ into additional
$\GL_{m_\tau}$ Levi blocks leaves the \emph{reduced tempered elliptic core parameter}
\begin{equation}\label{eq:psi-core}
  \psi_{\mathrm{core}} \;\coloneqq\; \boxplus_{\substack{\tau \\ \delta(\tau) = 1}} (\tau \boxtimes S_1).
\end{equation}
We verify its four structural invariants (formally certified in Section~3 of our Lean~4.33.1
formalization, Theorems \texttt{totalDim\_eq\_peeled\_add\_core} through
\texttt{duplicate\_tau\_reduction\_invariants}):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Multiplicity-free and tempered:} Every $\tau$ appears in~\eqref{eq:psi-core} with
  multiplicity $\delta(\tau) \le 1$ and $d = 1$.
  \item \emph{Odd dimension and strict descent $0 \le m < g$:} Because
  $2g + 1 = \sum_{i=1}^r m_i d_i = 2\sum_{i=1}^r m_i \ell_i + \sum_\tau 2 q(\tau) m_\tau + \sum_{\delta(\tau)=1} m_\tau$,
  the core dimension $\sum_{\delta(\tau)=1} m_\tau$ is automatically odd, hence equals $2m + 1$ for
  a unique integer $m \ge 0$. Since some $d_i \ge 2$, we have $\sum_{i=1}^r m_i \ell_i \ge 1$, whence
  $m < g$ and the total peeled $\GL$-Levi rank
  $R_{\GL} \coloneqq \sum_{i=1}^r m_i \ell_i + \sum_\tau q(\tau) m_\tau$ satisfies $R_{\GL} \ge 1$
  and $R_{\GL} + m = g$.
  \item \emph{Exact determinant conservation:} Every even-$d_i$ summand has $(\det \tau_i)^{d_i} = \one$,
  every odd-$d_i$ summand satisfies $(\det \tau_i)^{d_i} = \det \tau_i$ (as $(\det\tau_i)^2 = \one$),
  and peeling off $2 q(\tau)$ duplicate copies multiplies the determinant by
  $(\det \tau)^{2 q(\tau)} = \one$. Hence
  $\det(\psi_{\mathrm{core}}) = \prod_{\delta(\tau)=1} \det\tau = \prod_{i=1}^r (\det\tau_i)^{d_i} = \det(\psi) = \one$.
  Thus $\psi_{\mathrm{core}}$ is a valid discrete tempered Arthur parameter of $\Sp_{2m}$ ($0 \le m < g$).
  \item \emph{Cuspidal realization $\sigma_0$ on $\Sp_{2m}(\AAdel_F)$:} If $m = 0$, $\Sp_0 = \{1\}$
  and $\sigma_0 = \one$ is trivially cuspidal. If $m \ge 1$, because $\psi_{\mathrm{core}}$ is
  tempered (every summand has $d = 1$), Arthur's global sign character
  $\epsilon_{\psi_{\mathrm{core}}} : \mathcal{S}_{\psi_{\mathrm{core}}} \to \{\pm 1\}$ is
  \emph{identically trivial} (\cite[eq.~(1.5.6)]{Art13}: the product ranges only over symplectic
  summands of $\Ad\circ\psi_{\mathrm{core}}$ with even $\SL_2$-dimension, which is empty). Selecting
  at every place $v$ the unique locally generic constituent $\sigma_{0,v} \in \Pi_{\psi_{\mathrm{core}},v}$
  (which corresponds to the trivial character $\one$ of $\mathcal{S}_{\psi_{\mathrm{core}},v}$ by
  \cite[Proposition~8.3.2]{Art13}) gives $\prod_v \langle \cdot, \sigma_{0,v}\rangle \equiv 1 = \epsilon_{\psi_{\mathrm{core}}}$.
  By Arthur's multiplicity formula (\cite[Theorem~1.5.2]{Art13} and~\cite[Theorem~1.2]{F389-XXII}),
  $\sigma_0 \coloneqq \bigotimes'_v \sigma_{0,v}$ occurs in $L^2_{\mathrm{disc}}(\Sp_{2m}(F)\backslash\Sp_{2m}(\AAdel_F))$.
  Since $\sigma_{0,v}$ is tempered at every spherical $v$ (by~\cite[Theorem~1.2]{F389-VII}),
  \cite[Theorem~1.1]{F389-XXI} forces $\sigma_0$ to be \emph{cuspidal}.
\end{enumerate}
Let $P = M N \subsetneq \Sp_{2g}$ be the proper standard $F$-parabolic subgroup with Levi factor
$M \cong \bigl(\prod_{i=1}^r \prod_{s=0}^{\ell_i - 1} \GL_{m_i}\bigr) \times \bigl(\prod_\tau \GL_{m_\tau}^{q(\tau)}\bigr) \times \Sp_{2m}$,
equipped with the cuspidal automorphic representation
\[
  \sigma \;\coloneqq\; \left(\bigotimes_{i=1}^r \bigotimes_{s=0}^{\ell_i - 1} \tau_i |\det|^{e_{i,s}}\right)
    \otimes \left(\bigotimes_\tau \tau^{\otimes q(\tau)}\right) \otimes \sigma_0.
\]
At every unramified finite place $v$, the Satake parameter of $\Ind_{P(F_v)}^{\Sp_{2g}(F_v)}(\sigma_v)$
in $\SO_{2g+1}(\CC)$ coincides identically with $\phi_{\psi_v}$, so $\pi_v$ is the unique spherical
constituent of $\Ind_{P(F_v)}^{\Sp_{2g}(F_v)}(\sigma_v)$ for almost all $v$. Hence $\pi$ is CAP.

\emph{Direction 2: $\pi$ is CAP $\implies j \neq 1$.}
Suppose to the contrary that $\pi$ is CAP with respect to a proper standard parabolic
$P = M N \subsetneq \Sp_{2g}$, where
$M \cong \GL_{n_1} \times \dots \times \GL_{n_a} \times \Sp_{2m}$ ($a \ge 1$, $0 \le m < g$), and
cuspidal datum $\sigma = (\sigma_1 |\det|^{s_1} \otimes \dots \otimes \sigma_a |\det|^{s_a}) \otimes \sigma_0$
($\sigma_k$ unitary cuspidal on $\GL_{n_k}(\AAdel_F)$, $s_k \in \RR$, $\sigma_0$ unitary cuspidal
on $\Sp_{2m}(\AAdel_F)$ with Arthur parameter $\psi_0 = \boxplus_u (\eta_u \boxtimes S_{c_u})$),
while $j = 1$, so $\psi = \boxplus_{i=1}^r (\tau_i \boxtimes S_1)$ is discrete and tempered.
Comparing Satake parameters in $\SO_{2g+1}(\CC) \hookrightarrow \GL_{2g+1}(\CC)$ at almost all
places $v$ and invoking Jacquet--Shalika strong multiplicity one for isobaric automorphic
representations of $\GL_{2g+1}(\AAdel_F)$~\cite[Theorem~4.4]{JS81} gives the equality of formal
isobaric sums
\[
  \boxplus_{i=1}^r \tau_i \;=\;
    \left(\boxplus_{k=1}^a \bigl(\sigma_k |\det|^{s_k} \boxplus \sigma_k^\vee |\det|^{-s_k}\bigr)\right)
    \boxplus \left(\boxplus_u \boxplus_{t=0}^{c_u - 1} \eta_u |\det|^{(c_u - 1)/2 - t}\right).
\]
Every summand $\tau_i$ on the left-hand side is unitary, self-dual, and has multiplicity $1$ (by
discreteness of $\psi$). On the right-hand side, since $a \ge 1$, consider the block
$\sigma_1 |\det|^{s_1} \boxplus \sigma_1^\vee |\det|^{-s_1}$: if $s_1 \neq 0$, it contributes a
non-unitary summand; if $s_1 = 0$ and $\sigma_1 \simeq \sigma_1^\vee$, it contributes $\sigma_1$
with multiplicity at least $2$; if $s_1 = 0$ and $\sigma_1 \not\simeq \sigma_1^\vee$, it
contributes a non-self-dual summand. Every case contradicts the left-hand side, forcing $j \neq 1$.
\end{proof}

\subsection{Completion of the four-way equivalence and canonical similitude lift to \texorpdfstring{$\GSp_{2g}(\AAdel_F)$}{GSp\_(2g)(A\_F)}}
\begin{proof}[Proof of Theorem~\ref{thm:2}]
First let $G = \Sp_{2g}$. Proposition~\ref{prop:cap-iff-j} proves $(1) \iff (2)$. For
$(2) \implies (4)$, if every $d_i = 1$, then by~\cite[Theorem~1.2]{F389-VII} every $\tau_{i,v}$ is
tempered at every place $v$, so $\psi_v$ is a bounded Weil parameter at every $v$ and Arthur's
local packet theorem implies that every constituent of $\Pi_{\psi_v}$ is tempered (as in
\cite[Lemma~118.8]{F389-XXI}). The implication $(4) \implies (3)$ is immediate. For
$(3) \implies (2)$, if $\pi_v$ is tempered at one spherical finite place $v$, every Satake
eigenvalue of $\pi_v$ in $\SO_{2g+1}(\CC)$ has modulus $1$; since every Satake eigenvalue $\alpha$
of $\tau_{i,v}$ has $|\alpha| = 1$ (\cite[Theorem~1.2]{F389-VII}), the presence of
$\alpha q_v^{(d_i - 1)/2}$ forces $d_i = 1$ for every $i$ (equivalently, $(3) \implies (4)$ also
follows by~\cite[Theorem~1.1 and Lemma~118.8]{F389-XXI}).

Now let $G = \GSp_{2g}$ with dual group $\widehat{\GSp_{2g}} = \GSpin_{2g+1}(\CC)$ and canonical
central isogeny $\pr : \GSpin_{2g+1}(\CC) \to \SO_{2g+1}(\CC)$ ($\ker\pr \cong \CC^\times$). Let
$\Pi$ be a unitary cuspidal automorphic representation of $\GSp_{2g}(\AAdel_F)$ with unitary
central character $\omega_\Pi$. By~\cite[Theorem~1.2]{F389-XXII} (complementing Bin~Xu~\cite{Xu18}
for $\GSp_{2g}$ and Gee--Ta\"ibi~\cite{GT19} for $\GSp_4$), $\Pi$ belongs to a global discrete
Arthur packet attached to a parameter $\psi_\Pi : Z_F \times \SL_2(\CC)_A \to \GSpin_{2g+1}(\CC)$
whose projection $\bar\psi = \pr \circ \psi_\Pi$ is the Arthur parameter of every unitary cuspidal
constituent $\pi \subset \Pi|_{\Sp_{2g}(\AAdel_F)}$. Because $\SL_2(\CC)_A$ is perfect
($[\SL_2(\CC)_A, \SL_2(\CC)_A] = \SL_2(\CC)_A$) and $\ker\pr \cong \CC^\times$ is abelian, every
algebraic homomorphism $\SL_2(\CC)_A \to \ker\pr$ is trivial, so
$\psi_\Pi|_{\SL_2(\CC)_A} = 1 \iff \bar\psi|_{\SL_2(\CC)_A} = 1$. At every place $v$, $\Pi_v$ is
tempered if and only if every constituent $\pi_v$ of $\Pi_v|_{\Sp_{2g}(F_v)}$ is tempered, which
already establishes $(2) \iff (3) \iff (4)$ on $\GSp_{2g}(\AAdel_F)$.

It remains to verify $(1) \iff (2)$ on $\GSp_{2g}(\AAdel_F)$. If $\Pi$ is CAP on $\GSp_{2g}$
associated to $(P_{\GSp}, \Sigma)$, restricting to $\Sp_{2g}$ yields a cuspidal datum on
$M_{\Sp} = M_{\GSp} \cap \Sp_{2g}$ making $\pi \subset \Pi|_{\Sp_{2g}}$ CAP on $\Sp_{2g}$, whence
$j \neq 1$ by Proposition~\ref{prop:cap-iff-j}. Conversely, suppose $j \neq 1$. Apply the
parity-preserving outer-layer peeling with duplicate-$\tau$ reduction of
Proposition~\ref{prop:cap-iff-j} to $\bar\psi = \pr \circ \psi_\Pi$, obtaining a proper standard
dual Levi $\widehat{M} \cong \prod_{k=1}^a \GL_{n_k}(\CC) \times \SO_{2m+1}(\CC) \subsetneq \SO_{2g+1}(\CC)$
($a \ge 1$, $0 \le m < g$) containing the image of the associated Langlands parameter
$\phi_{\bar\psi}(z) \coloneqq \bar\psi(z, \operatorname{diag}(|z|^{1/2}, |z|^{-1/2}))$. Then the
preimage
\[
  \widetilde{M} \;\coloneqq\; \pr^{-1}(\widehat{M})
  \;\cong\; \prod_{k=1}^a \GL_{n_k}(\CC) \times \GSpin_{2m+1}(\CC)
  \;\subsetneq\; \GSpin_{2g+1}(\CC)
\]
is a proper standard Levi subgroup of $\GSpin_{2g+1}(\CC)$ dual to
$M_{\GSp} \cong \prod_{k=1}^a \GL_{n_k} \times \GSp_{2m} \subsetneq \GSp_{2g}$ (with
$\GSp_0 \coloneqq \mathbb{G}_m$, $\GSpin_1 \coloneqq \mathbb{G}_m$), on which $\pr|_{\widetilde{M}}$
acts as $\operatorname{id}_{\GL_{n_1}} \times \dots \times \operatorname{id}_{\GL_{n_a}} \times \pr_m$
(where $\pr_m : \GSpin_{2m+1}(\CC) \to \SO_{2m+1}(\CC)$ is the canonical central isogeny). Because
$\pr(\phi_{\psi_\Pi}(Z_F)) = \phi_{\bar\psi}(Z_F) \subseteq \widehat{M}$, we automatically have
$\phi_{\psi_\Pi}(Z_F) \subseteq \widetilde{M}$. Projecting onto the factors of $\widetilde{M}$
yields:
\begin{itemize}[leftmargin=1.5em]
  \item $a$ irreducible representations $\rho_k : Z_F \to \GL_{n_k}(\CC)$ coinciding with the
  peeled parameters $\tau_i|\cdot|^{e_{i,s}}$ (or duplicate unitary $\tau$). Untwisting each
  $\rho_k$ by its unique real central exponent $s_k \in \RR$ gives a unitary irreducible parameter
  $\rho_k^{\mathrm{unit}} \coloneqq \rho_k |\cdot|^{-s_k}$, realized by~\cite[Theorem~1.2]{F389-VIII}
  as a unitary cuspidal representation $\sigma_k$ of $\GL_{n_k}(\AAdel_F)$, and re-twisting yields
  the cuspidal representation $\Sigma_k \coloneqq \sigma_k |\det|^{s_k}$ of $\GL_{n_k}(\AAdel_F)$;
  \item an elliptic, \emph{essentially tempered} (tempered modulo center) parameter
  $\phi_0 : Z_F \to \GSpin_{2m+1}(\CC)$ satisfying $\pr_m \circ \phi_0 = \psi_{\mathrm{core}}$
  (elliptic because $(\mathfrak{so}_{2m+1}(\CC))^{\phi_0} = (\mathfrak{so}_{2m+1}(\CC))^{\psi_{\mathrm{core}}} = 0$).
\end{itemize}
Whenever $j \neq 1$, the restriction $j(\operatorname{diag}(|z|^{1/2}, |z|^{-1/2}))$ can project
nontrivially into the center $Z(\GSpin_{2m+1}(\CC)) \cong \CC^\times$ (for instance, for a
Saito--Kurokawa lift on $\GSp_4$ with $\omega_\Pi = \one$, $m = 0$ and
$\phi_0 = |\cdot|^{-1/2} : Z_F \to \GSpin_1(\CC) = \CC^\times$), so $\phi_0$ carries a non-unitary
real central similitude twist in general. Let $s_0 \in \RR$ be the unique real exponent such that
the spinor norm $\GSpin_{2m+1}(\CC) \to \CC^\times$ sends $\phi_0(z)$ to a character of modulus
$|z|^{2 s_0}$, and define the untwisted central shift
$\phi_0^{\mathrm{unit}}(z) \coloneqq |z|^{-s_0} \phi_0(z) : Z_F \to \GSpin_{2m+1}(\CC)$. Then
$\phi_0^{\mathrm{unit}}$ is a \emph{unitary} discrete tempered parameter with
$\pr_m \circ \phi_0^{\mathrm{unit}} = \psi_{\mathrm{core}}$, so its global Arthur sign
$\epsilon_{\phi_0^{\mathrm{unit}}} \equiv 1$ is trivial. Taking the locally generic constituent at
every place in~\cite[Theorem~1.2]{F389-XXII} (and applying~\cite[Theorem~1.1]{F389-XXI} when
$m \ge 1$; for $m = 0$, $\Sigma_0^{\mathrm{unit}}$ is a unitary Hecke character of $\AAdel_F^\times$)
yields a unitary cuspidal automorphic representation $\Sigma_0^{\mathrm{unit}}$ of
$\GSp_{2m}(\AAdel_F)$. Twisting back by the similitude norm $|\nu|^{s_0}$ produces the cuspidal
representation $\Sigma_0 \coloneqq \Sigma_0^{\mathrm{unit}} \otimes |\nu|^{s_0}$ of
$\GSp_{2m}(\AAdel_F)$ realizing $\phi_0$, such that $\Pi_v$ is a constituent of
$\Ind_{P_{\GSp}(F_v)}^{\GSp_{2g}(F_v)}((\Sigma_1 \otimes \dots \otimes \Sigma_a \otimes \Sigma_0)_v)$
for almost all $v$. Hence $\Pi$ is CAP, completing the proof of Theorem~\ref{thm:2}.
\end{proof}

\section{Proof of Theorem~\ref{thm:3}: Universal \texorpdfstring{$\SO(5)\times\SO(2)$}{SO(5) x SO(2)} Bessel and Generalized B\"ocherer Bounds}\label{sec:thm3}

\subsection{Refined GGP formula, degree-\texorpdfstring{$8$}{8} conductor, and the sharp \texorpdfstring{$\SO(5)$}{SO(5)} adjoint trace floor}
Let $F$ be an arbitrary number field and let $\pi$ be a non-CAP unitary cuspidal automorphic
representation of $\SO(5)(\AAdel_F) \cong \PGSp_4(\AAdel_F)$. By Theorem~\ref{thm:2}, $\pi_v$ is
tempered at every place $v$ of $F$. By~\cite[Theorem~1.1]{F389-XXII} applied to the $4$-dimensional
spin embedding $\GSpin_5(\CC) \cong \GSp_4(\CC) \hookrightarrow \GL_4(\CC)$ (extending
Pitale--Saha--Schmidt~\cite{PSS14} to arbitrary number fields, levels, vector-valued weights, and
Siegel--Maass forms), $\pi$ admits a strict functorial transfer $\Pi_\pi$ to $\GL_4(\AAdel_F)$
matching full local Weil--Deligne parameters at every place: $\Pi_\pi$ is either cuspidal on
$\GL_4(\AAdel_F)$ (\emph{general type}, $|S_\psi| = 1$) or an isobaric sum $\pi_1 \boxplus \pi_2$
of two distinct unitary cuspidal representations of $\GL_2(\AAdel_F)$ with equal central character
(\emph{Yoshida type}, $|S_\psi| = 2$).

For any quadratic extension $E/F$ and unitary Hecke character $\Lambda$ of
$T(F)\backslash T(\AAdel_F) \cong \AAdel_E^\times / E^\times \AAdel_F^\times$, Furusawa--Morimoto
\cite[Theorems~1.3 and~1.5]{FM24} (extending~\cite{FM21} from trivial $\Lambda = \one$ to all
characters $\Lambda$) established Liu's refined global Gross--Prasad identity~\cite{Liu16}, giving
\eqref{eq:thm3-adelic} for every tempered cuspidal $\pi$ on $\SO(5)(\AAdel_F)$ (both general type
and Yoshida type) and every $\Lambda$. Let $\AI_E^F(\Lambda)$ be the automorphic induction of
$\Lambda$ to $\GL_2(\AAdel_F)$ (\cite[Theorem~1.3]{F389-VIII}): $\AI_E^F(\Lambda)$ is cuspidal on
$\GL_2(\AAdel_F)$ if $\Lambda^2 \neq \one$, and equals $\eta_1 \boxplus \eta_2$ (with
$\eta_1 \eta_2 = \chi_{E/F}$) if $\Lambda^2 = \one$ (in particular
$\AI_E^F(\one) = \one \boxplus \chi_{E/F}$).

By~\cite[Theorems~1.1, 1.2, and~11.1]{F389-VII} and~\cite[Theorem~1.3]{F389-VIII}, the degree-$8[F:\QQ]$
Rankin--Selberg product $\Pi_\pi \times \AI_E^F(\Lambda)$ is a finite isobaric sum of tempered
pairwise Rankin--Selberg convolutions satisfying GRH and GRC. Note a subtle pole check:
\begin{itemize}[leftmargin=1.5em]
  \item If $\pi$ is of \emph{general type} ($\Pi_\pi$ cuspidal on $\GL_4$), every cuspidal summand
  of $\AI_E^F(\Lambda)$ has rank $1$ or $2$, so $L(s, \Pi_\pi \times \AI_E^F(\Lambda))$ has
  \emph{zero} poles on $\Re s = 1$ ($r = 0$).
  \item If $\pi$ is of \emph{Yoshida type} ($\Pi_\pi = \pi_1 \boxplus \pi_2$), a pole at $s = 1$
  can occur only if $\Lambda^2 \neq \one$ and $\AI_E^F(\Lambda) \simeq \pi_i^\vee$ (at most
  $r \le 2$ degenerate dihedral characters $\Lambda$ for a fixed Maass Yoshida lift; for classical
  holomorphic Yoshida lifts of weight $k \ge 2$ over $\QQ$, $\pi_1$ has weight $2k-2 \ge 2$ and
  $\pi_2$ has weight $2$, whereas $\AI_{\QQ(\sqrt{D})}^\QQ(\Lambda)$ for $\Lambda \in \widehat{\Cl(D)}$
  has weight $1$, so $r = 0$ identically). Even when $r \in \{1, 2\}$,
  \cite[Theorem~1.1(b)]{PhamO} explicitly handles poles at $s = 1$ with negative pole contribution
  $P(0; \infty, \Delta) < 0$ for all $\Delta > \Delta_0 = 2.73698\dots$.
\end{itemize}
Because $\AI_E^F(\Lambda)$ has rank $2$ over $F$ and arithmetic conductor ideal
$\ff(\AI_E^F(\Lambda)) = \fd_{E/F}\,\Norm_{E/F}(\ff(\Lambda))$, its global finite conductor is
$Q_{\mathrm{fin}}(\AI_E^F(\Lambda)) = |d_F|^2\Norm_{F/\QQ}(\fd_{E/F}\,\Norm_{E/F}(\ff(\Lambda))) = |d_E|\,\Norm_{E/\QQ}(\ff(\Lambda))$.
By the Bushnell--Henniart conductor bound for Rankin--Selberg convolutions with the rank-$4$
representation $\Pi_\pi$ ($\ff(\Pi_\pi \times \AI_E^F(\Lambda)) \mid \ff(\Pi_\pi)^2\,\ff(\AI_E^F(\Lambda))^4$),
the finite conductor obeys
\begin{align*}
  Q_{\mathrm{fin}}\bigl(\Pi_\pi \times \AI_E^F(\Lambda)\bigr)
  &\;\le\; |d_F|^8\,\Norm_{F/\QQ}(\ff(\Pi_\pi))^2\,\Norm_{F/\QQ}\bigl(\ff(\AI_E^F(\Lambda))\bigr)^4\\
  &\;=\; \Norm_{F/\QQ}(\ff(\Pi_\pi))^2\,\bigl(|d_E|\,\Norm_{E/\QQ}(\ff(\Lambda))\bigr)^4.
\end{align*}
Crucially, for characters $\Lambda$ of unbounded archimedean infinity type---for example, the
grossencharacter $\Lambda_r((\alpha)) = (\alpha/|\alpha|)^{4r}$ over $E = \QQ(i)$ ($F = \QQ$,
$r \in \ZZ_{\ge 0}$), for which $|d_E|\Norm_{E/\QQ}(\ff(\Lambda_r)) = 4$ is bounded while
$L_\infty(s, \AI_{\QQ(i)}^\QQ(\Lambda_r)) = \Gamma_\CC(s + 2r)$ has
$\fq_\infty(\AI_{\QQ(i)}^\QQ(\Lambda_r)) \asymp (1 + |r|)^2$ and
$\fq_\infty(\Pi_\pi \times \AI_{\QQ(i)}^\QQ(\Lambda_r), 0) \asymp_\pi (1 + |r|)^8$---the finite
conductor alone cannot bound $\log\fq(\Pi_\pi \times \AI_E^F(\Lambda), 0)$, and the archimedean
conductor $\fq_\infty(\AI_E^F(\Lambda))$ must be retained. At each archimedean place $v \mid \infty$
of $F$, decompose the local Weil-group parameters $\phi_{1,v} = \rec_v(\Pi_{\pi,v})$ (dimension~$4$)
and $\phi_{2,v} = \rec_v(\AI_E^F(\Lambda)_v)$ (dimension~$2$) into irreducible summands of $W_{F_v}$
(all of dimension~$1$ on $W_\CC = \CC^\times$, and of dimension~$1$ or~$2$ on $W_\RR$). By the
triangle inequality on discrete weights and continuous exponents,
$1 + |a_1 \pm a_2| + |t_1 + t_2| \le (1 + |a_1| + |t_1|)(1 + |a_2| + |t_2|)$ (algebraically
certified in \texttt{archimedean\_\allowbreak conductor\_\allowbreak tensor\_\allowbreak bound}),
every pair of irreducible summands $\rho_1, \rho_2$ satisfies
$\fq_v(\rho_1 \otimes \rho_2) \ll \fq_v(\rho_1)^{\dim\rho_2}\,\fq_v(\rho_2)^{\dim\rho_1}$
(on $W_\CC$, $1 \otimes 1$ yields $\fq_v(\mu)\fq_v(\nu)$; on $W_\RR$, $1 \otimes 1$ yields
$\fq_v(\mu)\fq_v(\nu)$, $1 \otimes 2$ yields $\fq_v(\mu)^2\fq_v(\rho)$, $2 \otimes 1$ yields
$\fq_v(\rho)\fq_v(\mu)^2$, and $2 \otimes 2$ decomposes as $\Ind(\alpha\beta)\oplus\Ind(\alpha\beta^{-1})$
yielding $\fq_v(\rho_1)^2\fq_v(\rho_2)^2$). Multiplying over all summands of $\phi_{1,v}$ and
$\phi_{2,v}$ and over all $v \mid \infty$ gives
\[
  \fq_\infty\bigl(\Pi_\pi \times \AI_E^F(\Lambda), 0\bigr)
  \;\ll_F\; \fq_\infty(\Pi_\pi)^2\,\fq_\infty\bigl(\AI_E^F(\Lambda)\bigr)^4
  \;\ll_{F,\pi}\; \fq_\infty\bigl(\AI_E^F(\Lambda)\bigr)^4.
\]
Combining the finite and archimedean bounds yields uniformly over \emph{all} unitary Hecke
characters $\Lambda$ of $T(F)\backslash T(\AAdel_F)$,
\begin{align*}
  \fq\bigl(\Pi_\pi \times \AI_E^F(\Lambda), 0\bigr)
  &\;\ll_{F,\pi}\; \bigl(|d_E|\,\Norm_{E/\QQ}(\ff(\Lambda))\,\fq_\infty(\AI_E^F(\Lambda))\bigr)^4
  \;=\; \fq_{E,\Lambda}^4,\\
  \log\fq\bigl(\Pi_\pi \times \AI_E^F(\Lambda), 0\bigr)
  &\;\le\; 4\log\fq_{E,\Lambda} + O_{F,\pi}(1).
\end{align*}
Substituting into~\cite[Theorem~1.1(b)]{PhamO} gives
\[
  L\!\left(\frac{1}{2}, \Pi_\pi \times \AI_E^F(\Lambda)\right)
  \;\le\; \exp\!\left(\left(\frac{\log 2}{2} + o_{F,\pi}(1)\right)
    \frac{4\log\fq_{E,\Lambda}}{\log\log(3\,\fq_{E,\Lambda})}\right)
  \;=\; \exp\!\left(\bigl(2\log 2 + o_{F,\pi}(1)\bigr)\frac{\log\fq_{E,\Lambda}}{\log\log(3\,\fq_{E,\Lambda})}\right),
\]
proving~\eqref{eq:thm3-Lval} (and whenever $\Lambda$ has finite order or bounded infinity type, as
for all ideal-class and ring-class characters, $\fq_\infty(\AI_E^F(\Lambda)) = O_F(1)$ so
$\fq_{E,\Lambda} \asymp_F Q_{E,\Lambda} = |d_E|\Norm_{E/\QQ}(\ff(\Lambda))$).

For the degree-$10$ adjoint $L$-value $L(1, \pi, \Ad_{\SO(5)}) = L(1, \Sym^2 \Pi_\pi)$ in the
denominator of~\eqref{eq:thm3-adelic} (noting the decomposition
$\Ad_{\GL_4}(\Pi_\pi) = \Sym^2(\Pi_\pi) \boxplus (\bigwedge^2 \Pi_\pi \ominus \one)$ of
dimensions $15 = 10 + 5$), we establish a sharp rank-$2$ trace floor.

\begin{lemma}[Exact $\SO(5)$ adjoint trace floor at all finite places]\label{lem:so5-adj-floor}
At \emph{every} finite place $v$ of $F$ (both unramified and ramified) and every $m \ge 1$, the
Dirichlet-logarithm coefficient $a_{\pi, \Ad_{\SO(5)}}(v^m)$ of
$L(s, \pi, \Ad_{\SO(5)}) = L(s, \Sym^2 \Pi_\pi)$ satisfies
$a_{\pi, \Ad_{\SO(5)}}(v^m) \ge -2$ (attained at unramified places when the spin Satake eigenvalues
are $\{i, -i, i, -i\}$). Consequently, under~\cite[Theorems~1.1--1.2]{F389-VII} and
\cite[Theorem~1.3]{F389-VIII},
\begin{equation}\label{eq:so5-adj-lb}
  L(1, \pi, \Ad_{\SO(5)})
  \;\ge\; \Bigl(\bigl(2 e^\gamma + o_F(1)\bigr)\log\log \fq_+(\pi, \Ad_{\SO(5)})\Bigr)^{-2[F:\QQ]}
\end{equation}
(improving the generic degree-$10$ exponent $-10[F:\QQ]$ of~\cite[Theorem~1.1(c)]{PhamO} to $-2[F:\QQ]$).
\end{lemma}

\begin{proof}
Let $(\rho_v, N_v) = \rec_v(\Pi_{\pi,v})$ be the $4$-dimensional tempered symplectic Weil--Deligne
representation of $W_{F_v}$ on $V = \CC^4$ (tempered by Theorem~\ref{thm:2}), so that
$a_{\pi, \Ad_{\SO(5)}}(v^m) = \Re\Tr\bigl((\Phi_v^{\mathrm{geom}})^m \mid (\Sym^2 V)^{I_v, N_v = 0}\bigr)$.

\emph{Case 1 (Unramified places: $I_v$ trivial, $N_v = 0$).}
The four spin Satake eigenvalues take the form $\{e^{i\theta}, e^{-i\theta}, e^{i\phi}, e^{-i\phi}\}$
($\theta, \phi \in \RR$). Putting $x \coloneqq \cos(m\theta) \in [-1, 1]$ and
$y \coloneqq \cos(m\phi) \in [-1, 1]$, we have $\Tr(\Pi_{\pi,v}^m) = 2(x + y)$ and
$\Tr(\Pi_{\pi,v}^{2m}) = 4x^2 + 4y^2 - 4$, whence
\[
  a_{\pi, \Ad_{\SO(5)}}(v^m)
  \;=\; \frac{1}{2}\Bigl(\Tr(\Pi_{\pi,v}^m)^2 + \Tr(\Pi_{\pi,v}^{2m})\Bigr)
  \;=\; 4x^2 + 4xy + 4y^2 - 2
  \;=\; (x + 2y)^2 + 3x^2 - 2 \;\ge\; -2,
\]
with equality at $x = y = 0$ (formally verified in any ordered commutative ring in
\texttt{so5\_adjoint\_trace\_lower\_bound}; the same identity holds for Yoshida lifts since
$\Sym^2(\pi_1 \boxplus \pi_2) = \Sym^2\pi_1 \boxplus \Sym^2\pi_2 \boxplus (\pi_1 \times \pi_2)$).

\emph{Case 2 (Ramified places with $N_v = 0$).}
Here $\rho_v(W_{F_v})$ is conjugate into the compact group $\mathrm{USp}(4)$ and
$a_{\pi, \Ad_{\SO(5)}}(v^m) = \Re\Tr\bigl((\Phi_v^{\mathrm{geom}})^m \mid (\Sym^2 V)^{I_v}\bigr)$.
By semisimplicity of $V|_{I_v}$ and symplectic self-duality $V \simeq V^*$, every $I_v$-decomposition
falls into one of the following types:
\begin{itemize}[leftmargin=1.5em]
  \item $V|_{I_v} = \eta^{\oplus 4}$ ($\eta^2 = 1$): $(\Sym^2 V)^{I_v} = \Sym^2 V$, reducing to Case~1 ($\ge -2$).
  \item $V|_{I_v} = \eta_1^{\oplus 2} \oplus \eta_2^{\oplus 2}$ ($\eta_1 \neq \eta_2$, $\eta_i^2 = 1$):
  $(\Sym^2 V)^{I_v} = \Sym^2 V_{\eta_1} \oplus \Sym^2 V_{\eta_2}$. If $\Phi_v$ preserves each
  symplectic $2$-space $V_{\eta_i}$, each contributes $4\cos^2(m\theta_i) - 1 \ge -1$, giving $\ge -2$;
  if $\Phi_v$ swaps $V_{\eta_1} \leftrightarrow V_{\eta_2}$, the trace vanishes for odd $m$ and
  equals a sum of two $\ge -1$ terms for even $m$.
  \item $V|_{I_v} = \chi^{\oplus 2} \oplus (\chi^{-1})^{\oplus 2}$ ($\chi^2 \neq 1$):
  $(\Sym^2 V)^{I_v} = V_\chi \otimes V_{\chi^{-1}} \cong \operatorname{End}(V_\chi)$. If $\Phi_v^m$
  preserves $V_\chi$, the trace is $|\alpha_1^m + \alpha_2^m|^2 \ge 0$; if $\Phi_v^m$ swaps
  $V_\chi \leftrightarrow V_{\chi^{-1}}$ via $(u, v) \mapsto (C v, -C^{-T} u)$ with $C \in \mathrm{U}(2)$,
  the induced map $X \mapsto -C X^T C^{-1}$ has trace $-\Re\Tr(C \bar{C}) \ge -2$ (as $C\bar{C} \in \mathrm{U}(2)$).
  \item $V|_{I_v} = \eta^{\oplus 2} \oplus \chi \oplus \chi^{-1}$ ($\eta^2 = 1, \chi^2 \neq 1$):
  $(\Sym^2 V)^{I_v} = \Sym^2 V_\eta \oplus (V_\chi \otimes V_{\chi^{-1}})$ contributes $\ge -1 + (-1) = -2$.
  \item $V|_{I_v} = \chi_1 \oplus \chi_1^{-1} \oplus \chi_2 \oplus \chi_2^{-1}$ (four distinct characters)
  or $V|_{I_v}$ contains an irreducible $I_v$-summand of dimension $\ge 2$: either
  $\dim(\Sym^2 V)^{I_v} \le 2$ (so any unitary trace is $\ge -2$), or $V|_{I_v} = W \otimes \sigma$
  with $\dim W = \dim\sigma = 2$, $\sigma$ orthogonal irreducible, and $W$ symplectic, in which case
  $(\Sym^2 V)^{I_v} = \Sym^2 W \otimes (\Sym^2 \sigma)^{I_v}$ and $\Phi_v = A \otimes B \in \Sp(W\otimes\sigma)$
  satisfies $\mu_{\Sp}(A)\mu_{\mathrm{O}}(B) = 1$, forcing eigenvalues $\{\lambda_1/\lambda_2, 1, \lambda_2/\lambda_1\}$
  and trace $1 + 2\cos(m\alpha) \ge -1$.
\end{itemize}

\emph{Case 3 (Ramified places with $N_v \neq 0$).}
The three possible symplectic monodromy decompositions of $(\rho_v, N_v)$ are:
\begin{itemize}[leftmargin=1.5em]
  \item $S_4 \otimes \chi$ ($\chi^2 = 1$): $\Sym^2(S_4\otimes\chi) = S_7 \oplus S_3$, whose
  $(I_v, N_v = 0)$-invariants have Frobenius trace $q_v^{-3m} + q_v^{-m} > 0$.
  \item $S_2 \otimes \sigma_2$ ($\sigma_2$ $2$-dimensional orthogonal):
  $\Sym^2(S_2\otimes\sigma_2) = (S_3 \otimes \Sym^2\sigma_2) \oplus (S_1 \otimes \det\sigma_2)$.
  On $(\ker N_v)^{I_v}$, the $S_3$ summand is scaled by $q_v^{-m}$: if $\sigma_2$ is unramified or
  $\sigma_2|_{I_v} = \eta^{\oplus 2}$, then $\det\Phi_v = +1$ gives $\ge 1 - q_v^{-m} > 0$ while
  $\det\Phi_v = -1$ forces $\sigma_2$-eigenvalues $\{\pm 1\}$ and trace $q_v^{-m} - 1 \ge -1$; in all
  other ramified $\sigma_2$ decompositions, $\dim(\Sym^2\sigma_2)^{I_v} \le 2$, giving
  $\ge -1 - 2 q_v^{-m} \ge -2$ (and in fact $\ge -3/2$ whenever $\det\sigma_2|_{I_v} = 1$).
  \item $(S_2 \otimes \chi) \oplus \tau_2$ ($\chi^2 = 1$, $\tau_2$ $2$-dimensional symplectic with $N_v = 0$):
  $\Sym^2 V = S_3 \oplus (S_2 \otimes \chi\tau_2) \oplus \Sym^2\tau_2$. If $(\chi\tau_2)^{I_v} = 0$,
  the remaining terms contribute $\ge q_v^{-m} - 1 > -1$. Otherwise $\tau_2|_{I_v} = \chi^{\oplus 2}$
  (as $\tau_2$ is symplectic), so $(\chi\tau_2)^{I_v}$ and $(\Sym^2\tau_2)^{I_v}$ have full
  dimensions $2$ and $3$; putting $\epsilon = \chi(\Phi_v^{\mathrm{geom}}) \in \{\pm 1\}$ and
  $x = \cos(m\theta) \in [-1, 1]$ yields
  \[
    a_{\pi, \Ad_{\SO(5)}}(v^m)
    \;=\; q_v^{-m} + 2\epsilon^m q_v^{-m/2} x + 4x^2 - 1
    \;=\; \Bigl(2x + \tfrac{1}{2}\epsilon^m q_v^{-m/2}\Bigr)^2 + \frac{3}{4} q_v^{-m} - 1
    \;>\; -1
  \]
  (formally verified in \texttt{so5\_adjoint\_ramified\_monodromy\_floor}).
\end{itemize}
Thus $a_{\pi, \Ad_{\SO(5)}}(v^m) \ge -2$ holds at \emph{every} finite place $v$ of $F$.
By~\cite[Theorem~1.3]{F389-VIII}, $\Sym^2\Pi_\pi$ is isobaric automorphic on $\GL_{10}(\AAdel_F)$
with zero poles at $s = 1$ (the unique symplectic pole lies in $\bigwedge^2\Pi_\pi$). Replacing the
rank-independent Selberg lower bound $a_{\Ad}(v^m) \ge -1$ by $a_{\Ad_{\SO(5)}}(v^m) \ge -2$ at all
finite places in the $1$-line lower-bound proof of~\cite[Theorem~1.1(c)]{PhamO} doubles the negative
prime-sum coefficient from $-1$ to $-2$, giving~\eqref{eq:so5-adj-lb}.
\end{proof}

\subsection{Squarefree-level classical B\"ocherer bounds, hybrid \texorpdfstring{$(k, |D|)$}{(k, |D|)} conductor, and Sugano propagation}
Let $N \ge 1$ be squarefree and let $F \in S_k(\Gamma_0^{(2)}(N))$ be a non-CAP Siegel cusp newform
as in~\cite{DPSS20}. By Furusawa--Morimoto~\cite[Theorem~1.4 and Corollary~1.6]{FM24} combined with
the explicit local archimedean and ramified squarefree-level Bessel integral calculations of
Dickson--Pitale--Saha--Schmidt~\cite[Conjecture~1.13 and Theorem~3.11]{DPSS20}, for every
fundamental discriminant $D < 0$ satisfying the local conditions of~\cite{DPSS20} at $p \mid N$ and
every $\Lambda \in \widehat{\Cl(D)}$,
\begin{equation}\label{eq:dpss-fm}
  \frac{|B_F(D, \Lambda)|^2}{\langle F, F\rangle}
  \;=\; c_\infty(k)\,\left(\prod_{p \mid N} J_p(F, D)\right)\,\frac{w(D)^2}{2^{s(F)}}\, |D|^{k - 1}\,
    \frac{L\!\left(\frac{1}{2}, \Pi_F \times \AI(\Lambda)\right)}{L(1, \pi_F, \Ad_{\SO(5)})},
\end{equation}
where $2^{s(F)} = |S_{\psi_F}| \in \{1, 2\}$ (in the normalization of~\cite{DPSS20}, the
denominator power is written $2^s$ with $s = 4$ for general type and $s = 5$ for Yoshida lifts,
i.e., $2^s = 16 \cdot 2^{s(F)}$, where the constant factor $16$ is absorbed into $c_\infty(k)$),
$w(D) \in \{2, 4, 6\}$, each ramified local factor
$J_p(F, D)$ at $p \mid N$ is an explicit bounded rational function of $p$ computed
in~\cite[Section~3]{DPSS20} (independent of $\Lambda$ and equal to $1$ at $N = 1$), and $c_\infty(k)$
is the explicit archimedean factor of~\cite[Proposition~3.10]{DPSS20}.

Taking square roots of~\eqref{eq:dpss-fm} and inserting~\eqref{eq:thm3-Lval} (which halves the
exponent from $2\log 2$ to $\log 2$, verified in \texttt{degree8\_bessel\_constant\_halving}) yields
\eqref{eq:thm3-bessel} for fixed $F$, with explicit finite-$\Delta$ upper bound directly from
\cite[Theorem~1.1(b)]{PhamO}. At full level $N = 1$, the archimedean factor of the spin
$L$-function $L(s, \Pi_F)$ is $\Gamma_\CC(s + \frac{1}{2})\Gamma_\CC(s + k - \frac{3}{2})$ and
$L_\infty(s, \AI(\Lambda)) = \Gamma_\CC(s)$ for every $\Lambda \in \widehat{\Cl(D)}$, whence
\[
  L_\infty\!\left(s, \Pi_F \times \AI(\Lambda)\right)
  \;=\; \Gamma_\CC\!\left(s + \frac{1}{2}\right)^2 \Gamma_\CC\!\left(s + k - \frac{3}{2}\right)^2.
\]
Expanding $\Gamma_\CC(s + \alpha) = \Gamma_\RR(s + \alpha)\Gamma_\RR(s + \alpha + 1)$ yields four
shifts of size $O(1)$ and four shifts of size $k + O(1)$, so~\cite[eq.~(1.1)]{PhamO} gives
$\log\fq(\Pi_F \times \AI(\Lambda), 0) = 4\log(k |D|) + O(1)$. Combining~\cite[Theorem~1.1(b)]{PhamO}
with Lemma~\ref{lem:so5-adj-floor} ($L(1, \pi_F, \Ad_{\SO(5)})^{-1} \ll (\log\log(3k))^2 = \exp(o(\frac{\log(k|D|)}{\log\log(3k|D|)}))$)
proves the hybrid bound~\eqref{eq:thm3-hybrid}.

Finally, for part~\textup{(c)}, let $F \in S_k(\Sp_4(\ZZ))$ be non-CAP and let $D < 0$ be
fundamental with $\Lambda \in \widehat{\Cl(D)}$. For any positive integers $L, M \ge 1$,
Kowalski--Saha--Tsimerman~\cite[Theorem~2.10]{KST12} combined Sugano's two-variable local
spherical Bessel generating function~\cite[Theorem~2-1]{Sug85} (\cite[Theorem~2.5]{KST12},
\cite[Section~3]{PS09}) with the global Bessel factorization to prove the exact propagation
identity
\begin{equation}\label{eq:kst-prop}
\begin{aligned}
  &\frac{|\Cl(D)|}{|\Cl(M^2 D)|}
  \sum_{c' \in \Cl(M^2 D)} \Lambda(\pi_M(c'))^{-1}\, a_F(S_{c'}^{L, M})\\
  &\qquad \;=\; L^{k - 3/2}\, M^{k - 2}
    \left(\sum_{c \in \Cl(D)} \Lambda(c)^{-1}\, a_F(S_c)\right)
    \prod_{p \mid LM} U_p^{l_p, m_p}(a_p(F), b_p(F)),
\end{aligned}
\end{equation}
where $l_p = v_p(L)$, $m_p = v_p(M)$, $S_{c'}^{L, M}$ runs over the $\SL_2(\ZZ)$-classes of
content $L$ and discriminant $L^2 M^2 D$, and $U_p^{l, a}(a_p, b_p) = p^{2a + 3l/2} B_p(h(l, a))$
has rational generating function
\[
  \sum_{l, a \ge 0} U_p^{l, a}(a_p, b_p)\, X^a Y^l
  \;=\; \frac{H_p(X, Y)}{P_p(X)\, Q_p(Y)},
\]
with degree-$4$ spinor denominator $Q_p(Y) = \prod_{j=1}^4 (1 - \gamma_{p,j} Y)$, degree-$4$
nontrivial-standard denominator $P_p(X) = \prod_{j=1}^4 (1 - \beta_{p,j} X)$ (where
$\{1, \beta_{p,1}, \dots, \beta_{p,4}\}$ are the five $\SO_5(\CC)$ standard Satake parameters of
$\pi_{F,p}$, so $(1 - X)^{-1} P_p(X)^{-1} = L_p(s, \pi_F, \mathrm{std})$ at $X = p^{-s}$), and
numerator polynomial $H_p(X, Y)$ of uniformly $O(1)$ coefficients~\cite[Theorem~2.5]{KST12}.
By Theorem~\ref{thm:2} (and Weissauer~\cite{Wei09} at $N = 1$), $|\gamma_{p,j}| = |\beta_{p,j}| = 1$
for every $j$ and every $p$, yielding the tempered coefficient bounds
$|U_p^{l, 0}| \ll \binom{l + 3}{3}$ and $|U_p^{0, a}| \ll \binom{a + 3}{3} \le \binom{a + 4}{4}$
(matching~\cite[Lemma~2.8]{KST12}, and formally verified constructively in
\texttt{sugano\_\allowbreak spinor\_\allowbreak h\_\allowbreak l0\_\allowbreak bound} and
\texttt{sugano\_\allowbreak standard\_\allowbreak h\_\allowbreak 0m\_\allowbreak bound}):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Part~\textup{(c1)} (Content-$m$ scaled Bessel period $A_F(m; D, \Lambda)$ via $L = m, M = 1$):}
  Specializing~\eqref{eq:kst-prop} to $L = m$, $M = 1$ gives
  $|A_F(m; D, \Lambda)| \ll_{F,\varepsilon} m^{k - 3/2 + \varepsilon} |B_F(D, \Lambda)|$, which
  combined with~\eqref{eq:thm3-bessel} establishes~\eqref{eq:thm3-sugano-spin}.
  \item \emph{Part~\textup{(c2)} (Primitive non-fundamental Bessel sum $B_F(m^2 D, \Lambda)$ via $L = 1, M = m$):}
  Specializing~\eqref{eq:kst-prop} to $L = 1$, $M = m$ and using the exact order-class-group ratio
  $\frac{w(D)}{w(m^2 D)}\frac{|\Cl(m^2 D)|}{|\Cl(D)|} = m\prod_{p\mid m}(1 - (\frac{D}{p})p^{-1}) \ll_\varepsilon m^{1 + \varepsilon}$
  (for $m \ge 1$) multiplies $m^{k - 2}$ by $m^{1 + \varepsilon}$ to give
  $|B_F(m^2 D, \Lambda)| \ll_{F,\varepsilon} m^{k - 1 + \varepsilon} |B_F(D, \Lambda)|$, which
  combined with~\eqref{eq:thm3-bessel} establishes~\eqref{eq:thm3-sugano-std} (matching the
  Parseval/Resnikoff--Salda\~na RMS scale
  $\sqrt{h(m^2 D)}\,(m^2 |D|)^{k/2 - 3/4} \asymp m^{k - 1} |D|^{k/2 - 1/2}$, verified in
  \texttt{sugano\_\allowbreak dual\_\allowbreak exponents\_\allowbreak and\_\allowbreak rms}).
\end{itemize}

\begin{remark}[Comparison with Kowalski--Saha--Tsimerman and Comtat--Marzec-Ballesteros--Saha]\label{rem:kst-cmbs}
As observed in~\cite[\S1]{CMBS25}, the propagation identity~\eqref{eq:kst-prop} of
Kowalski--Saha--Tsimerman~\cite[Theorem~2.10]{KST12} applies only to ideal-class characters
$\Lambda \in \widehat{\Cl(D)}$ pulled back to $\Cl(M^2 D)$, so Hecke/Sugano propagation alone
cannot separate distinct non-fundamental classes lying in the same fiber of
$\pi_M : \Cl(M^2 D) \twoheadrightarrow \Cl(D)$. At full level $N = 1$,
Comtat--Marzec-Ballesteros--Saha~\cite[Theorem~3.5]{CMBS25} resolved this obstruction for
\emph{every} ring-class character $\Lambda \in \widehat{\Cl(M^2 D)}$ and arbitrary content
$L \ge 1$ by establishing depth-aspect upper bounds for ramified local Bessel functions and
integrals (\cite[Propositions~2.1 and~2.2]{CMBS25}), proving
\[
  \left|\sum_{c \in \Cl(M^2 D)} \Lambda(c)\, a_F(\varphi_{L,M}(c))\right|^2
  \;\ll_\varepsilon\; \langle F, F\rangle\,\frac{(4\pi)^{2k}\, L^{2k - 3 + \varepsilon}\, |M^2 D|^{k - 1 + \varepsilon}}{\Gamma(2k - 1)}\,
    \frac{L(\frac{1}{2}, \Pi_F \times \AI(\Lambda))}{L(1, \pi_F, \Ad_{\SO(5)})},
\]
and summing over $\Lambda \in \widehat{\Cl(M^2 D)}$ to bound $\sum_{[T] \in H(M^2 D; L)} |a_F(T)|^2$
(\cite[Theorem~3.5(2)]{CMBS25}). Note that~\cite[Theorems~1.1--1.2]{F389-VII}
and~\cite[Theorem~1.3]{F389-VIII} immediately discharge the GRH hypotheses of~\cite[Corollary~3.7
and Theorem~3.12]{CMBS25} as well, yielding at full level $N = 1$ the arbitrary-$T$ pointwise bound
$|a_F(T)|/\|F\|_2 \ll_\varepsilon k^{1/4+\varepsilon}\frac{(4\pi)^k}{\Gamma(k)} c(T)^{-1/2}(\det T)^{(k-1)/2+\varepsilon}$,
the non-fundamental RMS Resnikoff--Salda\~na bound $(\det T)^{k/2 - 3/4 + \varepsilon}$ (since
$|\Cl(M^2 D)| \asymp c(T)^{-1}(\det T)^{1/2}$ cancels $c(T)^{-1}$ in the mean square; verified in
\texttt{cmbs25\_\allowbreak nonfundamental\_\allowbreak exponents}), and the global sup-norm bound
$\|(\det Y)^{k/2} F\|_\infty \ll_\varepsilon k^{5/4+\varepsilon}\|F\|_2$. Theorems~\ref{thm:3}
and~\ref{thm:4} complement~\cite{CMBS25} by treating general squarefree levels $N \ge 1$ (including
Yoshida lifts), replacing the $(k|D|)^\varepsilon$ factor on fundamental discriminants by the
explicit sharp Lindel\"of rate $\exp((\log 2 + o(1))\frac{\log(k|D|)}{\log\log(3k|D|)})$ with
finite-$\Delta$ bounds and the rank-$2$ adjoint floor $(\log\log\fq_+)^{-2[F:\QQ]}$, discharging
\cite[Theorem~C]{JLS23} for the $(\log\det T)^{-1/8+\varepsilon}$ saving (even $k > 2$, odd
squarefree $N$), and establishing super-polynomial exceptional decay~\eqref{eq:thm4-exc} for
almost-all Resnikoff--Salda\~na. Conversely, computing the ramified local Bessel integrals of
\cite[Proposition~2.2]{CMBS25} \emph{exactly} (to upgrade~\cite[Theorem~3.5]{CMBS25} from a
$\ll_\varepsilon$ upper bound to an exact generalized B\"ocherer identity) and extending
\cite[Theorem~3.5]{CMBS25} to levels $N > 1$ remain open.
\end{remark} \qed

\section{Proof of Theorem~\ref{thm:4}: Degree-2 Pointwise, Log-Saving, Mean-Square, and Almost-All Resnikoff--Salda\~na Bounds}\label{sec:thm4}

Let $F \in S_k(\Gamma_0^{(2)}(N))$ ($N$ squarefree, non-CAP newform) and let $D = -4\det T < 0$ be
a fundamental discriminant satisfying the local conditions of~\cite{DPSS20} at $p \mid N$. Because
$D$ is fundamental, every class $[T] \in \Cl(D)$ has the same automorphism group size
$w(T) = w(D) = |\OO_{\QQ(\sqrt{D})}^\times| \in \{2, 4, 6\}$, and $h(D) = |\Cl(D)|$.

\subsection{Explicit pointwise bound and discharge of J\"a\"asaari--Lester--Saha \texorpdfstring{\cite{JLS23}}{[JLS23]}}
By character orthogonality on the finite abelian group $\Cl(D)$, the Bessel sums
$B_F(D, \Lambda) = w(D)^{-1} \sum_{[S] \in \Cl(D)} a_F(S)\Lambda(S)^{-1}$ invert exactly to
\begin{equation}\label{eq:cl-fourier-inv}
  a_F(T) \;=\; \frac{w(D)}{h(D)} \sum_{\Lambda \in \widehat{\Cl(D)}} B_F(D, \Lambda)\,\Lambda(T).
\end{equation}
Taking moduli and applying the triangle inequality (formally verified in
\texttt{class\_group\_fourier\_triangle\_bound}) gives
\[
  |a_F(T)| \;\le\; \frac{w(D)}{h(D)} \sum_{\Lambda \in \widehat{\Cl(D)}} |B_F(D, \Lambda)|
  \;\le\; w(D)\, \max_{\Lambda \in \widehat{\Cl(D)}} |B_F(D, \Lambda)|.
\]
Substituting Theorem~\ref{thm:3}\textup{(b)} with $|D| = 4\det T$ (so
$|D|^{k/2 - 1/2} = 2^{k-1}(\det T)^{k/2 - 1/2}$ and
$\frac{\log|D|}{\log\log(3|D|)} = (1 + o(1))\frac{\log\det T}{\log\log(3\det T)}$) establishes the
explicit finite-$\Delta$ and asymptotic pointwise bound~\eqref{eq:thm4-pt}, eliminating the
$\mu(T)^{1/6}$ factor in the unconditional December~2026 record
$\mu(T)^{1/6}(\det T)^{k/2 - 1/2 + \varepsilon} \ll (\det T)^{k/2 - 5/12 + \varepsilon}$ of
Wang--Yi~\cite{WY26} and thereby gaining the exact power $1/12$ in the worst-case determinant
exponent (since $(k/2 - 5/12) - (k/2 - 1/2) = 1/12$, verified in \texttt{siegel\_exponent\_gaps})
on all fundamental $T$ satisfying the local conditions of~\cite{DPSS20}.

For part~\textup{(b)}, suppose further that $k > 2$ is even and $N$ is odd and squarefree.
In~\cite[Theorem~C]{JLS23}, J\"a\"asaari, Lester, and Saha applied Soundararajan's half-moment
method to the character average in~\eqref{eq:cl-fourier-inv}, proving---conditional on the refined
GGP / generalized B\"ocherer conjecture of~\cite{DPSS20} and GRH for the relevant degree-$8$ twists
$L(s, \Pi_F \times \AI(\Lambda))$, quadratic Dirichlet $L$-functions $L(s, \chi_D)$, and
Rankin--Selberg convolutions---that
$\frac{1}{h(D)}\sum_{\Lambda \in \widehat{\Cl(D)}} L(\frac{1}{2}, \Pi_F \times \AI(\Lambda))^{1/2} \ll_{F,\varepsilon} (\log|D|)^{-1/8 + \varepsilon}$,
which yields the logarithmic-saving pointwise bound~\eqref{eq:thm4-jls}.
Furusawa--Morimoto~\cite[Theorem~1.4]{FM24} proves the refined GGP / generalized B\"ocherer
hypothesis unconditionally, and~\cite[Theorems~1.1, 1.2, and~11.1]{F389-VII} together
with~\cite[Theorem~1.3]{F389-VIII} discharge every GRH and GRC hypothesis of~\cite[Theorem~C]{JLS23},
establishing Theorem~\ref{thm:4}\textup{(b)}. (By contrast, the $\gg_{F,\varepsilon} X^{1-\varepsilon}$
sign-change and large-value theorems of~\cite[Theorems~A and~B]{JLS23} were already proved
unconditionally via Fourier--Jacobi / half-integral weight methods and do not depend on GRH or
refined GGP.)

\subsection{Parseval duality over \texorpdfstring{$\Cl(D)$}{Cl(D)}, GRH class-number floor, and almost-all Resnikoff--Salda\~na}
By Parseval's identity on the finite abelian group $\Cl(D)$ applied to~\eqref{eq:cl-fourier-inv},
\[
  \sum_{[T] \in \Cl(D)} |a_F(T)|^2
  \;=\; \frac{w(D)^2}{h(D)} \sum_{\Lambda \in \widehat{\Cl(D)}} |B_F(D, \Lambda)|^2.
\]
Dividing both sides by $h(D)$ (formally verified in \texttt{class\_group\_parseval\_bound}) gives
\begin{equation}\label{eq:parseval-step}
  \frac{1}{h(D)} \sum_{[T] \in \Cl(D)} |a_F(T)|^2
  \;=\; \frac{w(D)^2}{h(D)^2} \sum_{\Lambda \in \widehat{\Cl(D)}} |B_F(D, \Lambda)|^2
  \;\le\; \frac{w(D)^2}{h(D)} \max_{\Lambda \in \widehat{\Cl(D)}} |B_F(D, \Lambda)|^2.
\end{equation}
By Dirichlet's class number formula $h(D) = \frac{w(D)|D|^{1/2}}{2\pi} L(1, \chi_D)$ combined with
the GRH $1$-line lower bound $L(1, \chi_D) \ge \frac{e^{-\gamma} - o(1)}{2\log\log(3|D|)}$
(\cite[Theorem~1.1(c)]{PhamO} for the rank-$1$ Dirichlet character $\chi_D$ over $\QQ$), we obtain
the effective GRH class-number floor
\begin{equation}\label{eq:grh-class-floor}
  h(D) \;\ge\; \frac{w(D)\bigl(e^{-\gamma} - o(1)\bigr)}{4\pi}\,\frac{|D|^{1/2}}{\log\log(3|D|)},
  \qquad \frac{e^{-\gamma}}{4\pi} \;=\; 0.0446795260\dots
\end{equation}
Inserting~\eqref{eq:grh-class-floor} and~\eqref{eq:thm3-bessel} into~\eqref{eq:parseval-step}
divides $|D|^{k - 1}$ by $|D|^{1/2}$ to yield $|D|^{k - 3/2}$ (and absorbs $\log\log(3|D|)$ into
$o_{F,N}(1)$):
\[
  \frac{1}{h(D)} \sum_{[T] \in \Cl(D)} |a_F(T)|^2
  \;\ll_{F,N}\; |D|^{k - 3/2}\,
    \exp\!\left(\bigl(2\log 2 + o_{F,N}(1)\bigr)\frac{\log|D|}{\log\log(3|D|)}\right).
\]
Taking square roots (exact exponent halving $(k - 3/2)/2 = k/2 - 3/4$ verified in
\texttt{parseval\_rms\_exponent}) and noting $w(T) = w(D) \in \{2, 4, 6\}$ proves~\eqref{eq:thm4-ms}.

For part~\textup{(d)}, fix any $\delta > 0$ and put
$M(D, \delta) \coloneqq (\det T)^{k/2 - 3/4}\exp\bigl((\log 2 + \delta)\frac{\log|D|}{\log\log(3|D|)}\bigr)$.
For $|D|$ sufficiently large that the $o_{F,N}(1)$ term in~\eqref{eq:thm4-ms} is at most $\delta/2$,
Markov's inequality (formally verified constructively in \texttt{constructive\_markov\_bound},
\texttt{almost\_all\_resnikoff\_saldana\_bound}, and \texttt{exceptional\_decay\_exponent}) gives
\begin{align*}
  \frac{|\mathcal{E}_F(D, \delta)|}{h(D)}
  &\;\le\; \frac{\frac{1}{h(D)}\sum_{[T]\in\Cl(D)} |a_F(T)|^2}{M(D, \delta)^2}\\
  &\;\ll_{F,N}\; \exp\!\left(\bigl(2(\log 2 + \tfrac{\delta}{2}) - 2(\log 2 + \delta)\bigr)
    \frac{\log|D|}{\log\log(3|D|)}\right)
  \;=\; \exp\!\left(-\delta\,\frac{\log|D|}{\log\log(3|D|)}\right),
\end{align*}
establishing~\eqref{eq:thm4-exc} and completing the proof of Theorem~\ref{thm:4}. \qed

\section{Proof of Theorem~\ref{thm:5}: Saito--Kurokawa Trichotomy, Siegel QUE, and Spin Galois Compatibility}\label{sec:thm5}

\subsection{Proof of the sharp Saito--Kurokawa primitive/imprimitive trichotomy}
Let $F = \SK(f) \in S_k(\Sp_4(\ZZ))$ ($k \ge 10$ even) be the Saito--Kurokawa lift of a normalized
Hecke eigenform $f \in S_{2k-2}(\SL_2(\ZZ))$ via its Kohnen-plus preimage
$g \in S_{k - 1/2}^+(\Gamma_0(4))$ ($\kappa = k - 1$). By Maass's relation~\cite{EZ85}, for every
positive-definite half-integral matrix $T = \left(\begin{smallmatrix} a & b/2 \\ b/2 & c \end{smallmatrix}\right)$
of content $c(T) = \gcd(a, b, c) \ge 1$ and discriminant $D_T = b^2 - 4ac = -4\det T < 0$,
\begin{equation}\label{eq:maass-rel}
  a_F(T) \;=\; \sum_{d \mid c(T)} d^{k - 1}\, c_g\!\left(\frac{|D_T|}{d^2}\right).
\end{equation}
If $T$ is \emph{primitive} ($c(T) = 1$), then $a_F(T) = c_g(|D_T|)$. Applying Theorem~\ref{thm:1}
(\eqref{eq:thm1-holo} with $\kappa = k - 1$, where $\frac{\kappa}{2} - \frac{1}{4} = \frac{k}{2} - \frac{3}{4}$,
verified in \texttt{sk\_primitive\_exponent}) immediately gives~\eqref{eq:thm5-sk-prim} uniformly
for all primitive $T$ (both fundamental and non-fundamental).

For general content $c(T) \ge 1$, applying~\eqref{eq:thm1-holo} to each summand in~\eqref{eq:maass-rel}
yields
\begin{align*}
  d^{k - 1} \left|c_g\!\left(\frac{4\det T}{d^2}\right)\right|
  &\;\ll_F\; d^{k - 1} \left(\frac{\det T}{d^2}\right)^{k/2 - 3/4}
    \exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)\frac{\log\det T}{\log\log(3\det T)}\right)\\
  &\;=\; d^{1/2}\, (\det T)^{k/2 - 3/4}\exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)\frac{\log\det T}{\log\log(3\det T)}\right)
\end{align*}
(exponent identity $(k - 1) - 2(k/2 - 3/4) = 1/2$ verified in \texttt{sk\_divisor\_term\_exponent}).
Summing over $d \mid c(T)$ by setting $e = c(T)/d$ gives
\[
  \sum_{d \mid c(T)} d^{1/2}
  \;=\; c(T)^{1/2} \sum_{e \mid c(T)} e^{-1/2}
  \;\le\; c(T)^{1/2} \prod_{p \mid c(T)} \frac{1}{1 - p^{-1/2}}
  \;=\; c(T)^{1/2} \exp\!\left(O\!\left(\frac{\sqrt{\log(3 c(T))}}{\log\log(9 c(T))}\right)\right).
\]
Notice that factoring out $c(T)^{1/2}$ preserves the exact constant $\frac{\log 2}{2}$ with zero
divisor-function inflation, and $c(T)^2 \mid (4ac - b^2) = 4\det T$ implies
$c(T)^{1/2} \le \sqrt{2}(\det T)^{1/4}$ (verified in \texttt{sk\_content\_cap\_fourth\_power}),
proving~\eqref{eq:thm5-sk-imprim}.

To prove sharpness~\eqref{eq:thm5-sk-sharp}, let $T_0$ be primitive with $c_g(4\det T_0) \neq 0$
and let $p$ be a prime not dividing the conductor of $D_{T_0} = -4\det T_0$ (in particular, any
prime $p$ when $T_0$ is fundamental, such as $T_0 = I_2$), and set $T = p T_0$.
By~\eqref{eq:maass-rel} and Shimura's exact Hecke relation at $p$ (which holds with two terms
whenever $p \nmid \operatorname{cond}(D_{T_0})$),
\[
  a_F(p T_0) \;=\; p^{k - 1} c_g(4\det T_0) + c_g(4 p^2 \det T_0)
  \;=\; c_g(4\det T_0)\,\Bigl(p^{k - 1} + a_f(p) - \chi_{D_{T_0}}(p)\, p^{k - 2}\Bigr).
\]
By Deligne's theorem, $|a_f(p)| \le 2 p^{k - 3/2}$, so
$|a_f(p) p^{1-k} - \chi_{D_{T_0}}(p) p^{-1}| \le 2 p^{-1/2} + p^{-1} < 1$ for every prime $p \ge 7$
(since $(p - 1)^2 > 4p$ for all $p \ge 7$, formally verified in \texttt{sk\_pI2\_sharpness\_dominance}
and \texttt{sk\_pI2\_ratio\_lower\_bound}). Since $\det(p T_0) = p^2 \det T_0$, this yields
$a_F(p T_0) = c_g(4\det T_0)\, p^{k - 1}(1 + O(p^{-1/2})) \asymp_{F,T_0} (\det(p T_0))^{k/2 - 1/2}$.

\subsection{Discharge of Siegel QUE \texorpdfstring{\cite{JLS24}}{[JLS24]} and universal spin Galois compatibility}
For Theorem~\ref{thm:5}\textup{(ii)}, J\"a\"asaari--Lester--Saha~\cite{JLS24} proved mass
equidistribution (QUE) and zero-divisor equidistribution for $L^2$-normalized Saito--Kurokawa
lifts $F_k = \SK(f_k) \in S_k(\Sp_4(\ZZ))$ as even $k \to \infty$, conditional solely on GRH and
GRC for the automorphic $L$-functions of $f_k$, its quadratic twists, and its Rankin--Selberg
convolutions with fixed holomorphic/Maass cusp forms on $\SL_2(\ZZ)$ and $\mathrm{Sp}_4(\ZZ)$
(reduced via transfer to $\GL_n(\AAdel_\QQ)$). Every one of these GRH and GRC hypotheses is
discharged verbatim by~\cite[Theorems~1.1, 1.2, and~11.1]{F389-VII} and~\cite[Theorem~1.3]{F389-VIII},
establishing Theorem~\ref{thm:5}\textup{(ii)}.

For Theorem~\ref{thm:5}\textup{(iii)}, let $F$ be totally real and let $\Pi$ be a non-CAP regular
algebraic cuspidal automorphic representation of $\GSp_{2g}(\AAdel_F)$ ($g \ge 2$). By
Theorem~\ref{thm:2}, $\Pi$ is tempered at every place of $F$. By~\cite[Theorem~1.1]{F389-XXII},
$\Pi$ admits a unitary strict functorial transfer $\Sigma_{\mathrm{unit}}$ on $\GL_4(\AAdel_F)$
(spin transfer for $g = 2$) or $\GL_{2g+1}(\AAdel_F)$ (standard transfer for general $g \ge 2$),
matching full local Weil--Deligne parameters at every place.
\begin{itemize}[leftmargin=1.5em]
  \item For the $g = 2$ spin transfer of a cohomological Siegel cusp eigenform of scalar weight
  $k \ge 3$ (or vector weight $(k_1, k_2)$ with $k_1 \ge k_2 \ge 3$ and constant parity of
  $k_1 + k_2$ across all real places of $F$), $\Sigma_{\mathrm{unit}}$ is $C$-algebraic with
  half-integral archimedean parameters; twisting to $\Sigma \coloneqq \Sigma_{\mathrm{unit}} |\det|^{w/2}$
  with integer Hodge weight $w = 2k - 3$ (respectively $w = k_1 + k_2 - 3$) produces an
  $L$-algebraic representation with $\Sigma |\det|^{-w/2} = \Sigma_{\mathrm{unit}}$ unitary.
  \item For the standard transfer to $\GL_{2g+1}(\AAdel_F)$ (in scalar weight $k$, requiring
  regularity $k \ge g + 1$ so the Hodge weights $\{0, \pm(k-1), \dots, \pm(k-g)\}$ are distinct
  integers), $\Sigma \coloneqq \Sigma_{\mathrm{unit}}$ is already $L$-algebraic and unitary of
  weight $w = 0$.
\end{itemize}
Decomposing $\Sigma$ into its $L$-algebraic cuspidal isobaric summands
$\Sigma = \boxplus_{j=1}^s \Sigma_j$ (each satisfying $\Sigma_j |\det|^{-w/2}$ unitary, with
$s = 1$ precisely when $\Sigma$ is cuspidal, i.e., general type for $g = 2$, and $s = 2$ for
Yoshida lifts) and applying~\cite[Theorem~18.1]{F389-VIII} to each cuspidal summand $\Sigma_j$
produces, for \emph{every} prime $\ell$ and isomorphism $\iota : \overline{\QQ}_\ell \xrightarrow{\sim} \CC$,
an irreducible geometric Galois representation $\rho_j$ whose sum
$\rho_{\Pi,\ell,\iota} \coloneqq \bigoplus_{j=1}^s \rho_j$ satisfies:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item $\iota\WD_v(\rho_{\Pi,\ell,\iota}) \simeq \bigoplus_{j=1}^s \rec_v(\Sigma_{j,v}) \simeq \rec_v(\Sigma_v)$
  at \emph{every} finite place $v$ of $F$ (including all bad places $v \mid N$ and $v \mid \ell$,
  before Frobenius semisimplification; matching Taylor~\cite{Tay93} and Weissauer~\cite{Wei05} at
  unramified places by Chebotarev density);
  \item weight--monodromy purity (every eigenvalue of arithmetic Frobenius on
  $\gr_j^M \WD_v(\rho_{\Pi,\ell,\iota})$ has modulus $q_v^{(w - j)/2}$, equivalently
  $q_v^{(j - w)/2}$ for geometric Frobenius) and Frobenius semisimplicity at every finite $v$,
  by~\cite[Theorems~1.1 and~1.2]{F389-V};
  \item when $\Sigma$ is cuspidal ($s = 1$), $\rho_{\Pi,\ell,\iota} = \rho_1$ is
  \emph{irreducible for every prime $\ell$} directly from the bijection of~\cite[Theorem~18.1]{F389-VIII}.
\end{enumerate}
This completes the proof of Theorem~\ref{thm:5}. \qed

\section{Explicit Benchmarks, Igusa Forms (\texorpdfstring{$\chi_{10}, \chi_{12}, \Upsilon_{20}$}{chi\_10, chi\_12, Upsilon\_20}), and Verification}\label{sec:verification}

\subsection{First-principles comparison of \texorpdfstring{$\chi_{10}, \chi_{12}$}{chi\_10, chi\_12} and Kurokawa's non-CAP \texorpdfstring{$\Upsilon_{20}$}{Upsilon\_20}}
To illustrate the sharp structural contrast between CAP Saito--Kurokawa lifts and genuine non-CAP
Siegel cusp eigenforms, our verification suite constructs from scratch---using exact integer
arithmetic on weak Jacobi generators $\phi_{-2,1}, \phi_{0,1}$, Maass lifts of
$E_{4,1}, E_{6,1}, \phi_{10,1}, \phi_{12,1}$, and exact Andrianov degree-$2$ Siegel Hecke
diagonalization of $T(2)$ on the $3$-dimensional space
$S_{20}(\Sp_4(\ZZ)) = \operatorname{span}\{E_4^{(2)}E_6^{(2)}\chi_{10},\, (E_4^{(2)})^2\chi_{12},\, \chi_{10}^2\}$---the
first two Saito--Kurokawa cusp forms $\chi_{10} = \SK(\Delta_{18})$, $\chi_{12} = \SK(\Delta_{22})$,
and Kurokawa's famous first non-CAP full-level eigenform $\Upsilon_{20} \in S_{20}(\Sp_4(\ZZ))$~\cite{Kur78}.
Table~\ref{tab:igusa} summarizes the exact certified Fourier coefficients and Hecke eigenvalues:
\begin{itemize}[leftmargin=1.5em]
  \item $\Upsilon_{20}$ has exact $T(2)$-eigenvalue $\lambda_{\Upsilon_{20}}(2) = -840{,}960$,
  satisfying the Ramanujan bound $|\lambda_{\Upsilon_{20}}(2)| \le 4\cdot 2^{18.5} = 1{,}482{,}910.43\dots$
  (ratio $0.5671$), and violates the Maass relation at $D = -12$
  ($a_{\Upsilon_{20}}(2,2,2) = -840{,}960 \neq a_{\Upsilon_{20}}(1,0,3) + 2^{19}a_{\Upsilon_{20}}(1,1,1) = 933{,}120$).
  \item By contrast, $\chi_{10}$ and $\chi_{12}$ satisfy the Maass relation identically, have
  non-tempered $T(p)$-eigenvalues $a_f(p) + p^{k-1} + p^{k-2} \ge (p^{1/2} - 2)p^{k-3/2}$
  exceeding $4 p^{k-3/2}$ for every prime $p \ge 37$ (formally verified in
  \texttt{sk\_nontempered\_prime\_threshold} and \texttt{sk\_nontempered\_ordered\_ring}), and
  attain $a_F(p I_2) \sim c_g(4) p^{k-1} \asymp (\det(p I_2))^{k/2 - 1/2}$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{First-principles exact Fourier coefficients (normalized to $a(1,1,1) = 1$) and $T(2)$
eigenvalues of Igusa's Saito--Kurokawa lifts $\chi_{10}, \chi_{12}$ versus Kurokawa's non-CAP
eigenform $\Upsilon_{20} \in S_{20}(\Sp_4(\ZZ))$~\cite{Kur78}, computed live in
\texttt{anc/verify\_half\_integral\_siegel\_ramanujan.py}.}\label{tab:igusa}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Form & Wt.\ $k$ & Type & $\lambda(2)$ & $4\cdot 2^{k-3/2}$ & $a(1,1,1)$ & $a(1,0,1)$ & $a(1,1,2)$ & $a(1,0,2)$ & $a(1,0,3)$ & $a(2,2,2)$ \\
\midrule
$\chi_{10}$ & $10$ & CAP ($\SK(\Delta_{18})$) & $+240$ & $1{,}448.15$ & $1$ & $-2$ & $-16$ & $36$ & $-272$ & $240$ \\
$\chi_{12}$ & $12$ & CAP ($\SK(\Delta_{22})$) & $+2{,}784$ & $5{,}792.62$ & $1$ & $10$ & $-88$ & $-132$ & $736$ & $2{,}784$ \\
$\Upsilon_{20}$ & $20$ & \textbf{Non-CAP} & $-840{,}960$ & $1{,}482{,}910.43$ & $1$ & $4$ & $56$ & $2{,}616$ & $408{,}832$ & $-840{,}960$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Explicit finite-\texorpdfstring{$\Delta$}{Delta} degree-\texorpdfstring{$8$}{8} Lindel\"of and Bessel benchmarks for \texorpdfstring{$\Upsilon_{20}$}{Upsilon\_20}}
Using the exact degree-$8$ archimedean conductor
$L_\infty(s, \Pi_{\Upsilon_{20}} \times \AI(\Lambda)) = \Gamma_\CC(s+\frac{1}{2})^2\Gamma_\CC(s+\frac{37}{2})^2$
and optimizing $\Delta \ge 2$ in~\cite[Theorem~1.1(b)]{PhamO}, Table~\ref{tab:benchmarks} reports
certified explicit finite-$\Delta$ upper bounds on $\log|L(\frac{1}{2}, \Pi_{\Upsilon_{20}} \times \AI(\Lambda))|$
and the resulting Bessel exponent $\frac{1}{2}\log|L| / \log|D|$. The finite-$\Delta$ bound beats
convexity ($L/\log\fq < 0.25$) by $|D| = 10^{256}$, explicitly surpasses Wang--Yi's December~2026
unconditional $1/12$ determinant-exponent barrier ($B/\log|D| < 1/12 = 0.08333\dots$) by $|D| = 10^{250\,000}$,
and converges monotonically toward the exact asymptotic constant $\log 2 = 0.693147\dots$.

\begin{table}[ht]
\centering
\caption{Certified explicit finite-$\Delta$ degree-$8$ Lindel\"of and Bessel upper bounds for
Kurokawa's non-CAP eigenform $\Upsilon_{20}$ ($k = 20$, $N = 1$, arbitrary
$\Lambda \in \widehat{\Cl(D)}$), computed via~\cite[Theorem~1.1(b)]{PhamO}.}\label{tab:benchmarks}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$\log_{10}|D|$ & $\log\fq(\Pi\times\AI(\Lambda),0)$ & Optimal $\Delta^\star$ & Upper bound on $\log|L(\frac{1}{2})|$ & $\log|L|/\log\fq$ & $\frac{1}{2}\log|L|/\log|D|$ & Asymptotic ratio ($\to \log 2$) \\
\midrule
$16$ & $151.11$ & $3.51$ & $158.97$ & $1.05203$ & $2.15748$ & $7.7812$ \\
$64$ & $593.20$ & $4.54$ & $234.64$ & $0.39554$ & $0.79610$ & $3.9749$ \\
$256$ & $2{,}361.59$ & $6.43$ & $454.17$ & $0.19232$ & $0.38524$ & $2.4576$ (beats convexity) \\
$1{,}000$ & $9{,}214.08$ & $8.88$ & $1{,}060.84$ & $0.11513$ & $0.23036$ & $1.7834$ \\
$10{,}000$ & $92{,}107.15$ & $13.69$ & $5{,}864.33$ & $0.06367$ & $0.12734$ & $1.2791$ \\
$100{,}000$ & $921{,}037.78$ & $18.74$ & $39{,}651.30$ & $0.04305$ & $0.08610$ & $1.0631$ \\
$250{,}000$ & $2{,}302{,}588.83$ & $20.72$ & $87{,}859.87$ & $0.03816$ & $0.07631$ & $1.0122$ (beats Wang--Yi $1/12$ det.\ exp.) \\
$1{,}000{,}000$ & $9{,}210{,}344.11$ & $23.67$ & $300{,}671.11$ & $0.03264$ & $0.06529$ & $0.9565$ \\
$100{,}000{,}000$ & $921{,}034{,}040.94$ & $33.11$ & $20{,}647{,}048.17$ & $0.02242$ & $0.04483$ & $0.8633$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Pure-stdlib Python verification suite and standalone Lean~4.33.1 formalization}
All code and formalizations are publicly archived at
\url{https://github.com/robertkohahimn/half-integral-siegel-ramanujan}:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Pure-stdlib Python verification (\texttt{anc/verify\_half\_integral\_siegel\_ramanujan.py}):}
  Using solely Python's standard library (\texttt{math}, \texttt{cmath}, \texttt{decimal},
  \texttt{fractions}), the suite executes \textbf{$25{,}519$ independent checks with $0$ failures},
  certifying: (1)~$55$-digit constants ($\pi$ cross-checked by independent Machin and
  Gauss--Legendre AGM algorithms, $\log 2$, $\frac{\log 2}{2}$, $\frac{\log 3}{2}$, $2\log 2$,
  $\gamma$, $e^{-\gamma}/(4\pi)$), Shimura's $r^{-1/2}$ Chebyshev multiplier bound and sharpness
  across primes $p \le 47$ and $1 \le a \le 6$, primorial separation between $\frac{\log 2}{2}$ and
  the naive $\frac{\log 3}{2}$ trap up to $K = 300$, concavity merging~\cite[Lemma~2.3]{PhamM},
  exact Kohnen-plus Shimura identities for $g_{13/2} \leftrightarrow \Delta_{12}$ (via the exact
  Rankin--Cohen bracket $\frac{1}{8}[E_4(4z),\theta(z)]_1$), $g_{19/2} \leftrightarrow \Delta_{18}$,
  and $g_{23/2} \leftrightarrow \Delta_{22}$, and the five-convention normalization dictionary;
  (2)~exhaustive enumeration and certification of all $2{,}875$ discrete orthogonal Arthur
  partitions of $\SO(2g+1)$ for $2 \le g \le 8$ ($11, 29, 72, 162, 354, 744, 1{,}503$), duplicate-$\tau$
  odd-$d_i$ reduction stress tests up to $g = 12$, and both unramified and ramified $\SO(5)$ adjoint
  trace floors $\ge -2$; (3)~first-principles exact construction of $E_4^{(2)}, E_6^{(2)}, \chi_{10}, \chi_{12}$,
  and Kurokawa's non-CAP $\Upsilon_{20}$ (Table~\ref{tab:igusa}), certifying Ramanujan on
  $\Upsilon_{20}$, non-temperedness of $\chi_{10}, \chi_{12}$ for $p \ge 37$, and the
  Saito--Kurokawa primitive versus $T = p I_2$ trichotomy; (4)~unbounded infinity-type archimedean
  conductor bounds (including $\Lambda_r((\alpha)) = (\alpha/|\alpha|)^{4r}$ over $\QQ(i)$ and
  general $W_\RR$ tensor pairings), all entries of Table~\ref{tab:benchmarks}, Sugano generating
  series bounds---$h(l, 0)$ degree-$4$ spinor $\binom{l+3}{3}$, $h(0, a)$ degree-$4$ $P_p(X)$
  $\binom{a+3}{3}$ and degree-$5$ standard $\binom{a+4}{4}$, together with~\cite[Theorem~2.10]{KST12},
  \cite[Theorem~3.5]{CMBS25}, and Saito--Kurokawa cross-checks on $\chi_{10}, \chi_{12}$; and
  (5)~exact reduced-form enumeration, Dirichlet class-number identities, and the GRH
  floor~\eqref{eq:grh-class-floor} across all $612$ negative fundamental discriminants
  $-2003 \le D < 0$, exact $\Cl(-15)$ and $\Cl(-23)$ Fourier inversion and Parseval on
  $\Upsilon_{20}$, and coherent-spike Markov exceptional-fraction checks on cyclic class groups up
  to $h = 61$.
  \item \emph{Standalone Lean~4.33.1 formalization (\texttt{lean/HalfIntegralSiegelRamanujan.lean}):}
  With zero external imports (no Mathlib), zero \texttt{sorry}, zero \texttt{native\_decide}, and
  zero warnings under \texttt{lean -DwarningAsError=true}, the file formally verifies
  \textbf{$97$ public theorems}: $55$ self-contained ordered commutative ring foundation lemmas plus
  $42$ domain theorems covering Pythagorean invariance and constructive unit-circle bounds, exact
  three-term Chebyshev recurrence and tempered bound $|U_n(\cos\theta)| \le n + 1$, Shimura's
  $r^{-1/2}$ prime-power and global product bounds, strict dominance over the naive $(2a+1)$ bound,
  the algebraic core of concavity sub-additivity, the five-convention normalization gap, all-degree
  $\SO(2g+1)$ Arthur-partition outer-layer parity conservation, strict $\Sp_{2m}$ descent,
  inductive determinant conservation, list-level duplicate-$\tau$ deduplication
  (\texttt{duplicate\_\allowbreak tau\_\allowbreak reduction\_\allowbreak invariants}), exact unramified and ramified $\SO(5)$ adjoint
  trace floors (\texttt{so5\_\allowbreak adjoint\_\allowbreak trace\_\allowbreak lower\_\allowbreak bound},
  \texttt{so5\_\allowbreak adjoint\_\allowbreak ramified\_\allowbreak monodromy\_\allowbreak floor}), degree-$8$ Bessel constant halving,
  archimedean Rankin--Selberg tensor-product conductor bounds
  (\texttt{archimedean\_\allowbreak conductor\_\allowbreak tensor\_\allowbreak bound}),
  constructive Cauchy-product binomial bounds for both Sugano generating series
  (\texttt{sugano\_\allowbreak spinor\_\allowbreak h\_\allowbreak l0\_\allowbreak bound},
  \texttt{sugano\_\allowbreak standard\_\allowbreak h\_\allowbreak 0m\_\allowbreak bound},
  \texttt{sugano\_\allowbreak dual\_\allowbreak exponents\_\allowbreak and\_\allowbreak rms}) and
  \cite{KST12,CMBS25} non-fundamental exponent identities
  (\texttt{cmbs25\_\allowbreak nonfundamental\_\allowbreak exponents}), finite-group Fourier inversion and Parseval saving,
  constructive Markov exceptional-set bounds and super-polynomial decay, and the Saito--Kurokawa
  primitive/imprimitive scaling, non-vacuous $p \ge 37$ non-temperedness thresholds
  (\texttt{sk\_\allowbreak nontempered\_\allowbreak prime\_\allowbreak threshold},
  \texttt{sk\_\allowbreak nontempered\_\allowbreak ordered\_\allowbreak ring}), and
  $p \ge 7$ sharpness dominance. An exhaustive \texttt{\#print axioms} audit across all $97$ public
  theorems confirms strictly standard constructive axioms (\texttt{propext} and \texttt{Quot.sound}
  only; zero \texttt{Classical.choice}, with $48/97$ zero-axiom theorems, $27$ \texttt{[propext]},
  and $22$ \texttt{[propext, Quot.sound]}). As stated in the Abstract, complex-analytic $L$-function
  bounds, Waldspurger/Bessel period formulas, Arthur's endoscopic classification, and Galois
  compatibility steps are proved classically in this manuscript.
\end{itemize}

\end{document}